\documentclass[11pt,letterpaper,twoside]{article}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.2in,textheight=9in,centering,
  headheight=14pt,headsep=17pt,footskip=26pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[hidelinks,bookmarksnumbered,pdfdisplaydoctitle]{hyperref}
\hypersetup{
  pdftitle={An Explicit Pseudorandom Generator for Width-Four Read-Once Branching Programs with o(log\texttwosuperior{} n) Seed Length},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Two-sided approximation of acceptance probabilities in a fixed reading order},
  pdfkeywords={pseudorandom generators, read-once branching programs, derandomization, small bias}}
\makeatletter
\def\ps@paper{%
  \def\@oddhead{\small\itshape Pseudorandomness for width-four branching programs\hfil\normalfont\small\thepage}%
  \def\@evenhead{\normalfont\small\thepage\hfil\itshape Qian Peng and Peiwei Wu}%
  \let\@oddfoot\@empty\let\@evenfoot\@empty}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\bits}{\{0,1\}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\SB}{\operatorname{SB}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{doi:#1}}}
\newcommand{\sect}[1]{Section~\ref{sec:#1}}
\newcommand{\lem}[1]{Lemma~\ref{lem:#1}}
\newcommand{\eqn}[1]{\eqref{eq:#1}}

\title{\vspace{-1.8em}\bfseries\LARGE
  An Explicit Pseudorandom Generator for\\[2pt]
  Width-Four Read-Once Branching Programs\\[2pt]
  with \boldmath\(o(\log^2 n)\) Seed Length}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}
  \qquad Peiwei Wu}
\date{December 30, 2026}

\begin{document}
\maketitle

\begin{abstract}
For fixed \(0<\varepsilon<1/2\), we construct an explicit unweighted
pseudorandom generator with seed length \(O_\varepsilon(\log^2 n/\log\log n)\)
for binary read-once branching programs of length \(n\) and width at
most four in a common known order. The fraction of accepting seeds
estimates the uniform acceptance probability to within \(\varepsilon\).
For \(L=\lceil\log_2(2n)\rceil\) and \(g=\lfloor\log_2 L\rfloor\),
error \(2^{-b}\) costs \(O((1+b/\log_2(2+b))L^2/(1+g))\) bits when
\(b=o(g\log_2(2g))\). This is subquadratic in \(L\) at error \(L^{-A}\)
for fixed \(A>0\), and our cost at error \(1/n\) remains quadratic.

Chronological order gives a factorial tail bound for excursions
between two states. A second moment with two translations of a three-state computation
keeps the error proportional to the excursion probability up to an
additive term. We bound the entropy cost of two resampling conditions.
For \(b=O(L)\) and large \(n\), a second explicit generator matches
our bounds yet fails the sibling parity condition and the counter
condition whenever the prescribed list of sizes is nonempty.
\end{abstract}

\section{Introduction}\label{sec:1}
A four-state program can switch sides on each all-ones block. How short
a seed reproduces the probability of ending on the other side?

Write \(U_j\) for a uniform \(j\)-bit string. Logarithms are binary except
for \(\ln\). For integers \(n,b\ge1\), put
\[
 L=\lceil\log(2n)\rceil,\qquad g=\lfloor\log L\rfloor,\qquad \beta=2b+50.
\]
Let \(h\) be the least positive integer with \(8^{h-1}(h-1)!\ge 2^{\beta+10}\).

\begin{theorem}[Uniform error tradeoff]\label{thm:main}
There is a single explicit family \(G_{n,b}\colon\bits^s\to\bits^n\)
such that every ordered binary read-once branching program \(P\) of
length \(n\) and width at most four satisfies
\[
 \big|\Pr[P(G_{n,b}(U_s))=1]-\Pr[P(U_n)=1]\big|\le 2^{-b}.
\]
With absolute implied constants, the seed length satisfies
\[
 s=\begin{cases}
 O\bigl(hL^2/(1+g)\bigr) & h\le g,\\
 O\bigl(\min\{n,L(L+b)\}\bigr) & h>g .
 \end{cases}
\]
A coordinate is computable in time polynomial in \(L+b\) with \(O(s)\)
work bits and random access to the seed.
\end{theorem}

At step \(i\) the program applies a map \(B_i(x_i)\) from the states
at boundary \(i-1\) to those at boundary \(i\). Its width is the
largest number of states at any boundary. The generator takes no
description of the program. The start, accepting set and transition
tables are arbitrary, and all seeds have equal weight. Every program
reads \(1,\ldots,n\) in order. Relabeling handles any one known order.

The bounds \((m/2)^{\lfloor m/2\rfloor}\le m!\le m^m\) for \(m\ge2\),
applied at the first crossing and just before it, give
\[
                   h=\Theta\bigl(1+b/\log(2+b)\bigr).
\]
Thus \(h=o(g)\) whenever \(b=o(g\log(2g))\). For example, if
\(b\le\sqrt g\) this follows directly, and otherwise
\(\log(2+b)\ge(\log g)/2\). We obtain \(s=o(L^2)\) in this range.
Two useful specializations for large \(n\) are
\[
\begin{array}{lll}
 \text{fixed }b & \text{error }2^{-b} &
       s=O_b\bigl(\log^2(2n)/\log\log(4n)\bigr),\\[2pt]
 b=\lceil A\log L\rceil & \text{error at most }L^{-A} &
       s=O_A\bigl(L^2/\log(2g)\bigr)\quad(A>0\text{ fixed}).
\end{array}
\]
For \(b=\Theta(L)\), in particular \(b=\lceil\log n\rceil\) for
error at most \(1/n\), we eventually have \(h>g\). Each of the
\(L-1\) levels of the ordinary tree then costs \(\Theta(L+b)\) bits.
Their total is \(\Theta(L^2)\), eventually below \(n\). The theorem
does not address unknown order at width four.

\paragraph{The width-four question.}
At fixed width and error, \(O(\log^2 n)\) bits suffice by
Nisan~\cite{nisan} and Impagliazzo, Nisan, and Wigderson~\cite{inw}.
Indeed a nonuniform logarithmic-space machine can store the time and
state while reading its random tape once.
Vadhan~\cite[Section~8.2.1, Open Problem~8.6, p.~292]{vadhan} asks for
an explicit generator with \(o(\log^2 n)\) seed bits for oblivious
read-once programs of width four. The question specifies no error
parameter. Chen et al.~\cite[Section~1]{ccdk} formulate the barrier
at constant error. Theorem~\ref{thm:main} gives this saving in a common
known order throughout the range above. The error reduction
of~\cite[Theorem~1]{ccdk} starts with inverse-polynomial error and
produces a weighted generator whose weights may have either sign.
Here the signs occur only in a proof identity.

For every fixed \(c>0\), one can already hit every width-four program
of density at least \(n^{-c}\) with \(O_c(L^{3/2})\) bits~\cite[Theorem~1.1]{pwhit}.
A hitting guarantee gives no estimate of the fraction of accepting
seeds. In the other direction, logarithmic seeds suffice at fixed
error for regular programs even through width five~\cite[Part IV,
Theorem~2]{pwthree}. Here both letters at each layer may, for
example, send all four states to the same state.

The fourth state matters as soon as a merger occurs. Once the program
reads a letter inducing a noninjective map, at most two images remain
at width three. At width four there may still be three. An arbitrarily
long product of permutations may intervene before the next merger.
The difficulty is to control all such intervals without paying a full
additive error for every pair of times.
Section~\ref{sec:9} compares the closest results and gives a four-state
example outside a known path condition.

\subsection{Rare excursions and the price of precision}\label{sec:1.1}
Give each of two sides a home state and a tracking state. The tracker
records that all bits so far in a block are ones. Switch sides at the end
of a block of length \(k\) precisely on \(1^k\). A switch has probability
\(2^{-k}\), yet many blocks can give appreciable switching probability.
Appendix~\ref{sec:A.3} gives the tables.
In a general program the departure and return times can vary, giving
quadratically many possible intervals. For a switch of fair probability
\(p\), even an error of order \(\sqrt p\) can be too large to sum.
We need a bound proportional to \(p\), apart from a term small enough
to sum by counting the intervals.

We pad smaller state sets with unused states and write distributions
as rows. A \emph{word} is the sequence of input-dependent maps on an
interval. Its product specifies the endpoint for every initial state
on the same input. An \emph{ordinary three-state test} has arbitrary
transitions and terminal set. A \emph{two-live test} has two live
states and an absorbing failure state. It accepts on survival, with
any final requirement folded into the last transition. A \emph{row}
is also our term for a sampled tape. We write \(U\) for independent
fair bits on the coordinates in question.

\paragraph{Why the factorial appears.}
On an interval where two fair transition rows stay far apart,
choose two distinguished states at each boundary. Redirect arrivals at
one of them to the other. This leaves a three-state program.
A signed identity restores the original path, one excursion at a time.
Between departure and arrival an excursion avoids both distinguished
states, so a two-live test recognizes it. Summed over departures from
distinguished states in both directions, the fair excursion probabilities
have total \(W<1/16\). We pay separately for a possible first arrival
from an undistinguished start. Subsequent excursions occupy disjoint
intervals in increasing order. Only one of the \((j-1)!\) orders of
any set of \(j-1\) such intervals contributes (\sect{7}). Consequently it
suffices to expand to depth \(h\). Intervals with appreciable contraction
let us forget a prefix (\sect{8}).

\paragraph{Why two translations appear.}
For excursions of joint fair probability \(p\) we seek an error
proportional to \(p\), up to a small additive term. We average over
a random row \(Z\) that can separate a cut and also has small parity
bias (\sect{2}). Squaring the conditional mean gives two translations
of the same three-state computations on a common input. The fair
probability of the intersection of the translated excursion events,
averaged over both translations, is close to \(p^2\).
Taking a square root then recovers \(p\) (\sect{6}).

A base row \(X\) handles intersections of two-live tests to high
precision (\sect{3}). For the three-state computations we reduce both
translations to permutation products and prescribed bits. We add
sparse rows at geometrically spaced marking rates. At a suitable rate
the touched factors contract unless certain intervening words send a
specified point to another. The total weight of the selected untouched
interiors permits a single recursive comparison at later rates
(\sect{4}).

As a rough comparison, before using the factorial saving, allowing
\(\Theta(1+b)\) words a separate suffix budget of order \(1+b\) each
would cost \(O((1+b)^2L^2/g)\) seed bits. Instead we telescope over
longer suffixes with a single budget \(K\) for their total index,
measured in units of marker mass. One long suffix can exhaust it.
At the first crossing the positive indices sum to \(K+1\).
Even after allowing one unit per word, the suffixes that must still
remember their starts account for at least \(K+1-M\) units, where \(M\)
bounds the number of words. Their joint probability under fair input
decays exponentially in this quantity.

A further saving comes from retaining literal probabilities in the
additive error. Of \(v\) prescribed bits suppose \(v_1\) are marked.
Every term in the mixed comparison vanishes unless the baseline
already supplies the other \(v-v_1\) bits. Keeping this indicator
on both sides of Cauchy--Schwarz costs a factor \(2^{v_1}\) relative
to \(2^{-v}\). Dropping it could cost \(2^v\). With the factorial
saving this reduces the sparse precision to \(O(hL)\) bits per rate.
The base and the indexed leaves can afford higher precision.

\paragraph{What the entropy bounds assume.}
One way to estimate a residue counter is to expose a nearly uniform
subcube on each support of the prescribed sizes. Another way to control
a program on a tree of intervals is to change one bit of a child while
preserving one chosen parity on each sibling. Sections~\ref{sec:10}
and~\ref{sec:11} bound the seed cost of these two requirements.
On the main branch our sampler has the second property at arity \(hL\).

For \(b=O(L)\) and sufficiently large \(n\), the explicit generator
in \sect{12.3} attains the same error and seed orders. Yet for every
\(2\le q\le L^2\) no two strings in the projection of its support onto
the first child of the root differ in just one bit. It also fails the
counter requirement whenever the prescribed list of sizes is nonempty.
Thus estimating each program's acceptance probability does not force
either form of resampling.

\subsection{Parameters and construction}\label{sec:1.2}
For \(b\ge n\) copy \(n\) uniform bits directly. Otherwise use the
ordinary tree in \sect{2.2} if \(g<2^{20}\), \(b>g^2\) or \(h>g\).
The test \(b>g^2\) saves a factorial calculation. Indeed \(h\le g\)
implies \(\beta+10\le(g-1)(3+\log g)\), which rules out \(b>g^2\)
for \(g\ge2^{20}\). Unless indicated otherwise, the construction and
the proof through \sect{8} now concern the remaining branch.

The expansion stops at depth \(h\), leaving at most \(M\) ordinary
three-state intervals in a term. All of them share the suffix budget
\(K\). We set
\[
\begin{aligned}
 M&=h+1,& M'&=2M, & c&=64\beta,\\
 K&=4(c+M+10), & c_*&=8(K+c+2M+10), & \tau&=64h .
\end{aligned}
\]
Here \(M'\) bounds the number of disjoint pieces before translation.
For translated tests the error allowance is \(2^{-c}\) times the fair
probability of the accompanying event, plus \(2^{-\tau L}\). The parameter \(\nu\) controls the count of
exceptional gaps and \(d\) sets the truncation degree. We choose the
precision \(P_0\) of a sparse row substantially below the precision
\(D\) of the base row. Specifically, put
\[
\begin{aligned}
 \nu&=2^{20}(K+2M+1), & d&=1024(\nu+c_*+1),\\
 a&=2048(d+\nu+c_*+1), & z_0&=a+g+20,\\
 k&=128\lceil z_0/g\rceil, & r&=16z_0,\\
 P_0&=4096(h+k), & D&=100(a+P_0+1).
\end{aligned}
\]
The following parameters determine the bias targets, the threshold
for counting touched units, and the spacing and number of rates.
\[
\begin{gathered}
 \Delta=2^{-DL},\qquad \delta_m=2^{-P_0L},\qquad
 \lambda=2^{-\beta-20-2g},\\
 T=2^{\lfloor g/4\rfloor},\qquad \ell=\lfloor g/8\rfloor,\qquad
 B=2^\ell,\qquad J=\lceil L/\ell\rceil .
\end{gathered}
\]
Use independent seed fields for the following samples, with
\(\SB(m,\delta)\) as defined in \sect{2.1}.
\begin{enumerate}
\item Generate \(X\) by \sect{3} with accuracy \(\Delta\).
\item For each \(1\le j\le J\), set \(l_j=\max(0,L-j\ell)\) and
\(p_j=2^{-l_j}\). Split a sample from \(\SB(nl_j,\delta_m)\) into
\(n\) consecutive blocks of \(l_j\) bits. Include \(i\) in \(M_j\)
exactly when block \(i\) is all zero. If \(l_j=0\), mark all positions
without drawing a mask seed. Independently draw \(D_j\) from
\(\SB(n,\delta_m)\).
\item Draw \(Z\) by the indexed tree of \sect{2.2} with parameter \(\lambda\).
\end{enumerate}
Writing \((y)_M\) for the string with bits outside \(M\) set to zero,
return
\begin{equation}\label{eq:1}
               S\oplus Z,\qquad S=X\oplus\bigoplus_{j=1}^J(D_j)_{M_j}.
\end{equation}
Here \(p_j\) is the rate under ideal independent marks.
All tests, cuts and choices of a preferred rate belong to the analysis.

\paragraph{Seed length.}
We have \(a=O(\beta)\) and \(k=O(1+\beta/g)=O(h)\) since
\(\beta\le h(3+\log h)\) and \(h\le g\).
Thus \(P_0=O(h)\) and \(D=O(\beta)=O(g^2)\).
Each mask and its accompanying row cost \(O(hL)\) bits and
\(J=O(L/g)\). The indexed tree costs \(O((D+\beta+g)L)\) bits.
The restriction row costs
\(O(DL^{3/2}\log(2L)+D^2L^{3/2})\) bits.
The latter two costs are \(o(L^2/g)\) uniformly since \(L\ge2^g\).
When \(h\le g\) and \(g<2^{20}\), the ordinary tree bound
\(O(L(L+b))\) is absorbed by an absolute constant in the stated
estimate, since \(b=O(g\log(2g))\) there. These constants and the
cutoff are large. Appendix~\ref{sec:A} gives the coordinate algorithm.

\section{Small bias and separation at a cut}\label{sec:2}

\subsection{Fourier conventions and the field sampler}\label{sec:2.1}

The analysis uses two properties of \(Z\). Separating a cut requires little randomness at each
join of a binary tree. The second moment in \sect{6} needs much smaller parity bias than this
calculation gives. Indexing the leaves by distinct monomial degrees supplies it using the same
base seed. We use the polynomial construction of Alon et al.~\cite[Proposition~3]{ag}
and the recursive seed reuse of Impagliazzo, Nisan, and Wigderson~\cite{inw}.

Write \(\chi_A(x)=(-1)^{\sum_{i\in A}x_i}\) and \(\widehat f(A)=\E_U f\chi_A\). Orthogonality
by cancellation on the symmetric difference gives Fourier inversion and Parseval. The norm
\(\|f\|_W=\sum_A|\widehat f(A)|\) is submultiplicative. The indicator of a prescribed bit
pattern has norm one, by expansion of the individual literals. A bounded function of \(k\)
affine bits, of modulus at most one, has norm at most \(2^{k/2}\) by Cauchy--Schwarz on the
formal \(k\)-cube and substitution. A row is \(\delta\)-biased when every nonempty character
has absolute mean at most \(\delta\). Its expectation error is at most \(\delta\|f\|_W\).

For \(m\ge1\) and integral \(q\ge 1\), construct \(\SB(m,2^{-q})\) as follows. Take the least
power of two \(t\ge q+\lceil\log(2m)\rceil\). In the binary coordinate basis of \(\F_{2^t}\)
take uniform independent \(x,y\) and output \(\langle y,x^i\rangle_{\F_2}\) for \(1\le i\le
m\). A nonzero parity gives a nonzero polynomial of degree at most \(m\). Averaging over \(y\)
gives zero away from the roots, so its bias is at most \(m2^{-t}\). This costs \(2t\) bits.

For completeness, start with \(u=1\) in the two-element field. With \(u\) of absolute trace
one, adjoin \(z\) with \(z^2+z=u\). Indeed \(v\mapsto v^2+v\) has kernel of size two and image
in the trace-zero hyperplane, hence exactly that hyperplane. The trace in dimension \(t\) is
\(\sum_{i<t}v^{2^i}\), nonzero as a functional by the maintained \(u\). The two conjugates of
\(z\) sum to one, so \(zu\) has absolute trace one in the new field by pairing summands \(t\)
places apart. Iterate with \(zu\). Multiplication in the basis \(1,z\) takes a constant number
of half-size multiplications and linear extra space, releasing each temporary after use. Thus
time is polynomial and space linear in the dimension. Binary powering handles a given index.
This also describes the small-bias samplers on seed strings below.

\subsection{Indexed leaves in an XOR tree}\label{sec:2.2}

Pad to \(N=2^{\lceil\log n\rceil}\) leaves by ignoring extra outputs. Let \(t\) be the least
power of two at least \((D+2)L\). The seed at height zero is a pair of field elements
\((x,y)\) in dimension \(t\). Leaves are numbered from one. Leaf \(i\) outputs \(\langle
y,x^i\rangle_{\F_2}\). At height \(j+1\) the seed consists of a height-\(j\) seed \(v\) of
length \(s_j\) and a fresh label for \(\SB(s_j,\lambda)\). Use \(v\) and \(v\oplus I\) for the
two children, where \(I\) is the label's output. Here and below all bias targets for samplers
are negative powers of two. Each child seed is marginally uniform.

\begin{lemma}[Parity bias and cuts]\label{lem:2}
With the indexed leaves, \(Z\) is \(\Delta\)-biased. Fix any XOR shift, an interval and a
split of the interval. In the expected transition from any state to any accepting set of a
width-\(w\) program on this interval, replacing the two sides of \(Z\) by independent draws
from their respective marginals changes the probability by at most \(3w L\lambda\).
\end{lemma}

\begin{proof}
Fix all the root seed coordinates after the first \(2t\) bits. The labels used at every
descendant are now fixed, by induction down the tree, since none uses a base coordinate. The
base at leaf \(i\) is \((x+u_i,y+v_i)\) for constants \(u_i,v_i\). For any nonempty parity on
\(A\), the coefficient vector paired with \(y\) is the coordinate vector of
\[
\sum_{i\in A}(x+u_i)^i .
\]
It has leading term \(x^{\max A}\). Averaging over \(y\) and counting roots proves the bias
claim. Identical leaf functions at all indices would lose this argument.

At a join, the averaging operator \(f(v)\mapsto\E_I f(v\oplus I)\) is diagonal in the
character basis and has norm at most \(\lambda\) on mean-zero functions. Replacing the two
child seeds by independent seeds changes acceptance by at most \(w\lambda\). Indeed, sum over
intermediate states the covariance of the left reach indicator and the right acceptance
indicator. Each covariance is bounded in modulus by \(\lambda\) by centering and
Cauchy--Schwarz. The same holds for shifted inputs and identity steps.

Start at the root, separating children at every join that straddles the cut and following the
one remaining straddling child, if any. Previously separated pieces are independent, so one
may fix the exterior when applying the join estimate. There are at most \(L\) joins. The
resulting marginal on each side is a product on the separated pieces. The identical comparison
applied with the other side ignored bounds the error in replacing either such product by the
original side marginal when that side is independent of the other. The three comparisons prove
the assertion.
\end{proof}

\paragraph{The ordinary tree.} In the fallback case of \sect{1.2} use the tree alone with
\(\lambda=2^{-b-L-5}\), starting at height zero with a single fair seed bit returned
unchanged. With \(N=2^{L-1}\) leaves, separating all joins costs at most
\(4(N-1)\lambda<2^{-b}\) and leaves independent
fair bits. When the tree would use at least \(n\) seed bits, return the unmodified \(n\)-bit
seed instead.

Put \(q_\lambda=\log(1/\lambda)\). At level \(j+1\) the increment in seed length is
\(O(q_\lambda+\log(2s_j))\). To bound the implicit logarithm, put \(u_j=s_j+q_\lambda^2+1\).
Then \(u_{j+1}\le u_j+O(\sqrt{u_j})\), whence \(\sqrt{u_j}\le\sqrt{u_0}+O(j)\). In both
constructions \(s_j\) is polynomial in \(L+b\). Substitution and summation
over \(L-1\) levels give \(O((D+\beta+g)L)\) bits for the indexed tree and
\(O(L(L+b))\) for the ordinary tree. To compute one leaf, follow its
address and apply each increment in place, discarding the label after use.

\section{High precision for intersections of two-live tests}\label{sec:3}

An excursion avoids both distinguished states until it ends. Two live
states suffice to recognize it. Squaring a conditional acceptance
probability introduces overlapping copies of these tests on the same
input. The following estimate controls their intersection.
\begin{lemma}[Overlapping survival tests]\label{lem:3}
There is an explicit row \(X\) with seed length \(O(DL^{3/2}\log(2L)+D^2L^{3/2})\) estimating the mean
of any intersection of at most eight two-live tests to within \(\Delta\). They may overlap and
each may have its own fixed translation. Disjoint consecutive tests can be concatenated in one
test by making a successful last step start the next test. An interval can be extended by
identity steps. Empty intervals give constant tests. Literal patterns and individual parity
tests are included.
\end{lemma}

We follow the restriction approach of Gopalan et al.~\cite{gmr} and Meka, Reingold, and
Tal~\cite{mrt}. There are two distinct estimates to prove. First, replacing part of the input
by a pseudorandom assignment must have little effect if we finish with fair bits. For this we
adapt the convex variation argument of Peng and Wu~\cite[Lemma~3.1]{pwhit}. Second, the
remaining coordinates must admit a single short fill even when the tests overlap. We use
independence of disjoint blocks within one test and a moment bound across tests.

\subsection{A bound uniform over restrictions}\label{sec:3.1}

We first control how much a convex function can change when its knots move. Applied to the
conditional value of a program, the resulting bound controls the low Fourier levels of every
restricted prefix.

\paragraph{Moving knots.} A knot is an interior point at which the slope changes.
For a nondecreasing sequence \(F_0,\ldots,F_m\) in
the pointwise order, each convex, piecewise affine, 1-Lipschitz with at most \(w\) interior
knots on an interval \(I=[a_0,b_0]\) of length at most two, put \(D_I=\|F_m-F_0\|_{\infty,I}\)
and \(\xi=2^{-q}\), with \(q\ge1\) an integer. Then, with \(J_w=2^{20(w+1)}\),
\begin{equation}\label{eq:2}
\sum_{i<m}\|F_{i+1}-F_i\|_{\infty,I}
 \le J_w(q+2)^{3w}(D_I+m\xi).
\end{equation}
On each affine segment of \(F_i\), the increment \(F_{i+1}-F_i\) is convex. Charge its maximum
to one endpoint of \(I\) or to a knot of \(F_i\). All endpoint charges sum to at most
\(2D_I\), proving also the zero-knot case.

The difficulty is that a knot can leave a short interval and later
return. We group visits into runs so that the cost of moving between
runs can be charged to variation at fixed points.
For indices charged to knots, group the diameters of the knot sets
in ranges \([s,2s)\) with \(s=2^v\xi\) for integers \(v\ge0\).
Give diameters below \(\xi\) their own range with \(s=\xi\).
Put the leftmost knot in the half-open bin
\([a_0+js/4,a_0+(j+1)s/4)\). All knots then lie in
\(I_j=I\cap[a_0+js/4,a_0+(j+9)s/4]\). For each range, give bins
with \(I_j\) at distance \(<s\) from either endpoint separate classes,
at most 20. Group the others by \(j\bmod 10\) and the dyadic distance
ranges \([\lambda,2\lambda)\) at both ends, with \(\lambda=2^u s\)
for integers \(u\ge0\). There are at most
\(40(q+2)^3\) classes. Different bins in one class have disjoint \(I_j\).

Within a class, read the indices in time order and form consecutive runs in the same bin. For
a run beginning at \(i\) put \(E=\sup_{I_j}(F_{i'}-F_i)\), where \(i'\) begins the next run or
is \(m\) for the last. These quantities sum to at most \(41D_I\) in the class. In fact, for a
move right, \(F_{i'}\) on \(I_j\) is the extrapolation of its leftmost line. \(F_i\) is at
least its own extrapolated line. At \(a_0,a_0+\lambda_L/2\) both lines agree with their
functions, where \(\lambda_L\) is the common left distance scale. Extrapolating to distance at
most \(2\lambda_L+9s/4\) costs at most ten times the sum of the increments at these two
points. For moves left use the corresponding two right points. At each fixed point these
increments telescope by monotonicity. The final run costs at most \(D_I\).

For diameters below \(\xi\), evaluating at a common point of \(I_j\) charges at most
\(E+5m'\xi\) in a run of \(m'\) indices, by the two Lipschitz bounds. Otherwise subdivide
\(I_j\) into at most nine cells of length at most \(s/4\). Each starting function has at most
\(w-1\) interior knots on each cell. Enlarge all increments except the last to the increments
between consecutive starting functions in this run. On each cell use the induction hypothesis
for that subsequence. The last increment costs at most \(E\) directly. The bound per run is at
most
\[
E+9J_{w-1}(q+2)^{3(w-1)}(E+m'\xi).
\]
This covers both diameter cases. Sum the run bounds and the endpoint charges. The ratio
\(2^{20}\) in the constants covers \(40\cdot41\cdot10\) and the endpoint terms,
proving~\eqn{2}.

\paragraph{Fourier coefficients of a prefix.} For binary deterministic matrices in width
\(w\) write \(T_i=(B_i(0)+B_i(1))/2\), \(R_i=(B_i(0)-B_i(1))/2\), and let \(\pi_i\) be the
fair state law at boundary \(i\). On a prefix of length \(l\) with real terminal column \(v\)
of sup norm at most one let \(V_i\) be the fair conditional expectation of the terminal value
given the start and the first \(i\) bits. Put \(x_+=\max(x,0)\). Then \(F_i(y)=\E(V_i-y)_+\)
on \([-1,1]\) satisfies~\eqn{2} by conditional Jensen and has at most \(w\) knots. Since
\(x\mapsto(x-y)_+\) is \(1\)-Lipschitz and \(\E|V_0|\le\E|V_l|\), its total change is bounded
by \(2\pi_l|v|\), with absolute values taken entrywise. For any value \(y\) of \(V_{i-1}\),
the expected absolute increment on
\(\{V_{i-1}=y\}\), including its probability, is at most \(2(F_i(y)-F_{i-1}(y))\). This
follows from zero conditional drift there and Jensen on the complement. Summing over the
possible \(y\) and over \(i\) gives
\begin{equation}\label{eq:3}
\sum_{i=1}^l\pi_{i-1}|R_i T_{i+1}\cdots T_l v|
 \le P_q(\pi_l|v|+n\xi),\qquad P_q=4wJ_w(q+2)^{3w}.
\end{equation}
Columns inside absolute values are taken entrywise. The two possible martingale increments
have opposite signs and the common absolute value on the left.

In the matrix expansion of the level-\(k\) Fourier coefficients, sum over all \(1\le
i_1<\dots<i_k\le l\) the quantities
\[
\pi_{i_1-1}\left|\left(\prod_{i=i_1}^l A_i\right)v\right|,
 \qquad A_i=\begin{cases}
 R_i,& i\in\{i_1,\ldots,i_k\},\\
 T_i,&\text{otherwise}.
 \end{cases}
\]
The product is ordered from left to right with increasing \(i\). This sum \(E_k\) bounds the
absolute Fourier mass on level \(k\). Apply~\eqn{3} before the second selected position for
each fixed tail, or up to \(l\) for \(k=1\). Both types of matrices contract the column sup
norm. For a fixed tail starting at \(i_2\), use its signed matrix product applied to \(v\)
as the terminal column at \(i_2-1\). The first term on the right of~\eqn{3} gives the
corresponding summand of \(E_{k-1}\). There are at most \(n^{k-1}\) tails, each contributing
at most \(P_q n\xi\) in additional error. We get
\[
E_0=\pi_l|v|,\qquad E_k\le P_q(E_{k-1}+n^k\xi).
\]
Use \(w=3^8\), \(u=(D+50)L\), \(d_0=32u\), \(q=(d_0+3)L\). For \(k\le d_0\), \(n^k\xi\le1\),
so the recursion gives \(E_k\le(2P_q)^k\). Hence the sum of all absolute Fourier coefficients
through that degree over the state indicators of any one fixed prefix is bounded by
\begin{equation}\label{eq:4}
C=(w+1)(d_0+1)(2P_q)^{d_0}.
\end{equation}
This holds also after fixing any positions. They may be kept as steps with \(R_i=0\).

\subsection{Fair completion of a partial assignment}\label{sec:3.2}

Run \(R=\lceil\sqrt L\rceil\) rounds. Each uses two independent \(\SB(n,\delta)\) strings for
mask and assignment, with
\[
\begin{aligned}
 c_X&=1+\lceil\log(w+1)\rceil+\lceil\log(d_0+1)\rceil+d_0\lceil\log(2P_q)\rceil,\\
 \delta&=2^{-400u-4c_X}.
 \end{aligned}
\]
Here \(2^{c_X}>C\). At each still free position with mask bit zero, use the corresponding
assignment bit. Positions with mask bit one remain free if they were free before the round.
All rounds use independent seeds.

To measure the cost of one restriction, condition on the past and
complete the positions left free by this round with independent fair
bits. In the expansion of the current product into average and difference
factors, stop each term at its \(d_0\)-th difference factor, leaving the
remaining matrix product intact.
Completed nonconstant terms contribute at most \(\delta C\) in total after averaging, since
every support must be entirely assigned to survive the fair completion. The constant is the
fair answer. For stopped terms with last position \(i\), denote prefix state vector Fourier
coefficients by \(a_i(A)\), assignment by \(Y\) and the set left free by \(F\).
Condition on the mask and assignment, then average only the fair bits
in the prefix. The row multiplying the common suffix is
\[
b_i=\sum_{|A|=d_0,\ \max A=i}a_i(A)\chi_A(Y)\ind_{\{A\cap F=\varnothing\}} .
\]
That suffix averages to a stochastic matrix conditional on the mask and assignment, hence
contracts row \(\ell_1\). For each fixed \(i\) the sum of squared Euclidean norms of the full
prefix coefficients is one by Parseval on the one-hot state. Diagonal terms see mask
probability at most \(2^{-d_0}+\delta\) by the subcube bound. Off-diagonal terms have
assignment bias at most \(\delta\) even with the mask fixed. Therefore \(\E\|b_i\|_2^2\le
2^{-d_0}+\delta+\delta C^2\). Bound \(\|b_i\|_1\) by \(\sqrt{w}\|b_i\|_2\). Telescoping the
actual rounds against a fair future, the discrepancy is bounded by
\begin{equation}\label{eq:5}
R\big(\delta C+n\sqrt{w(2^{-d_0}+\delta+\delta C^2)}\big)<2^{-4u}.
\end{equation}
In particular this covers intersections by the ordinary product automaton of width \(3^8\).

\subsection{Filling the free positions}\label{sec:3.3}

In a two-live test a pure step offers two permutations of the live states. At any other step,
called a slot, at least one option has at most one live image. When such an option has been
fixed, we call the step a \emph{separator}. Even if there is no live image, the start for a
hypothetical following block can be chosen arbitrarily.

Except with probability below \(2^{-3u}\), in all eight tests every interval without a
separator has at most
\[
b_0=128(D+50)R
\]
free slots. If the interval has at least \(16u\) original slots, choose \(16u\) of them and
designate one separating option at each. Given a first-round mask that fixes \(j\) of them,
the probability of avoiding these options is at most \(2^{-j}+\delta\). The function
\(2^{-j}\) of the mask has Walsh norm one, as a product of one-bit factors with values
\(1/2,1\). Its mean is at most \((3/4)^{16u}+\delta\). The probability of no separator is
therefore at most \((3/4)^{16u}+2\delta\). If there are fewer than \(16u\) slots, the
probability some \(b_0\) of them are still free is bounded by
\[
2^{16u}(2^{-b_0}+\delta)^R\le 2^{-5u}
\]
by independence of rounds. A union bound over at most \(8(n+1)^2\) intervals gives the claim.
These are tests fixed before the randomness, including their translations.

Cut after each separator. A successful passage specifies the next
start. Test each block from its specified start, even if an earlier
block fails. Survival is exactly the conjunction of these events on
disjoint bits within each test. Each block uses at
most \(b_0\) free slot bits and at most \(b_0+1\) parities from intervening pure portions,
since two-state permutation products are parities. Fixed steps not separating are
permutations. Write \(v_0=2b_0+2\). A nonzero fair block failure probability is at least
\(2^{-v_0}\) by uniformity on the image of an affine map.

\paragraph{A common fill.} Call the blocks of a single test a track. If on some track the
failure probabilities sum to at least \(4u\), take only that track up to its first crossing.
Its fair survival is at most \(\exp(-4u)\) and bounds the full event from above. Otherwise
take all the tracks. In either case the sum per track is at most \(5u\). Ignore impossible
failures. There are at most \(40u\,2^{v_0}\) remaining blocks. Let \(N_f\) count failures in
this list, and let \(N_t\) count those in track \(t\), padding with zero counts. Independence
within each track gives \(\E_U[3^{8N_t}]=\prod_j(1+(3^8-1)p_{tj})\), where \(p_{tj}\) are the
fair failure probabilities. H\"older across eight tracks now gives
\[
\E_U[3^{N_f}]\le \exp(5u(3^8-1)).
\]
The polynomial \(\sum_{j<k}(-1)^j\binom{N_f}j\) approximates the indicator of no failures with
pointwise error at most \(\binom{N_f}k\). This follows by the alternating binomial partial
sum, including when \(N_f=0\). Here the fill degree \(k=2^{20}u\) is
independent of the mask moment order. The fair expectation of the majorant is at
most \(2^{-k}\E_U[3^{N_f}]\), by taking the \(k\)-th summand of \((1+2)^{N_f}\). The Walsh
norms of the polynomial and the majorant are each at most
\[
(1+40u\,2^{2v_0})^k.
\]
Indeed, each failure indicator depends on at most \(v_0\) affine bits and has norm at most
\(2^{v_0/2}\). Expand the binomial coefficients as sums of products of distinct failure
indicators and use submultiplicativity. Use a fresh \(\SB(n,\delta_X)\) restricted to the free
positions, with
\[
\delta_X=2^{-100u-4k(v_0+\lceil\log(100u)\rceil)} .
\]
Transferring both polynomial and majorant costs less than \(2^{-4u}\) in total, including the
fair truncation errors. In the first-crossing case use nonnegativity and the upper bound by
this prefix under both laws. Together with the exceptional probability and~\eqn{5} this proves
\lem{3}. Here \(\log C=O(DL\log(2L))\) since \(D=O(g^2)\), and
\(v_0=O(D\sqrt L)\). The \(R\) rounds use \(O(DL^{3/2}\log(2L))\) bits
in total and the fill uses \(O(D^2L^{3/2})\). Decode a bit by finding its
first fixing round or using the final fill. By conditioning, the conclusion
holds for \(X\) translated by any independent offset, including a fixed
one.\hfill\qedsymbol

\section{Permutation products and a disjoint event}\label{sec:4}

Consider \(S\) in~\eqn{1}, before adding \(Z\). A long permutation computation may see many
marked positions whose combined effect is just one parity. We group such positions first. At
the first rate that touches sufficiently many groups in expectation, we can average over their
effective bits. When this averaging does not contract the product, it leaves point constraints
on untouched subwords. The main step is to fit those subwords into a single comparison at
later rates.

We adapt Kintali's sparse resampling and signed permutation averages
\cite[Section~3.3]{kintali}. The point constraints also arise in the
steering argument of Peng and Wu~\cite[Section~8.3]{pwhit}. Here we
retain events on the intervening words and estimate them recursively.

Write \(\rho\) for the standard orthogonal action of \(S_3\) on the plane perpendicular to
\((1,1,1)\) in \(\mathbb R^3\). The normalized projections \(u_1,u_2,u_3\) of the coordinate
vectors have mutual inner products \(-1/2\). Use column action, so a later permutation
multiplies on the left. A word \(W\) is an ordered product of binary permutation choices. Let
\begin{equation}\label{eq:6}
f(x)=\chi_A(x)\prod_{i=1}^{m_f}\langle v_i,\rho(W_i(x))w_i\rangle,\quad
             m_f\le r,
\end{equation}
where the vectors are real unit vectors. Each input position occurs at most once within a
word, and different words have disjoint coordinate sets. The parity may use any of their
coordinates and more. A constant sign is harmless.

\begin{lemma}[Permutation comparison]\label{lem:4}
Let \(H\) be the intersection of at most two two-live tests. Let \(C\) be a cylinder
specifying \(v\) distinct bits. The coordinate sets read by \(H,C,f\) are pairwise disjoint,
allowing overlap between the two tests in \(H\). For \(f\) count every position used in the
displayed representation, even if its effects cancel. Write \(p=\E_U H\), \(u_C=2^{-v}\),
\(p_C=p u_C\). A position where a fixed deterministic transition is used need not count as a
read. For every fixed shift \(z\),
\begin{equation}\label{eq:7}
\left|\E (HCf)(S\oplus z)-p_C\E_U f\right|
            \le u_C\left(2^{-a}p+2^{-256h L}\right)+2^{-aL}.
\end{equation}
\end{lemma}

With \(H\) fixed, summing~\eqn{7} over a family of cylinders \(C\)
with multiplicities charges the first two terms against \(\sum_C u_C\).
This is the fair expected number of cylinders that occur. For the lists
below, each exceptional gap gives at most three choices, and partitioning
by endpoint labels preserves the total mass. In particular
even the additive error \(2^{-256hL}\) carries this weight. The final \(2^{-aL}\) is
unweighted and pays for \emph{every} cylinder in the expansion, including those very unlikely
under fair input. The coefficient norm of each readout multiplies both costs. This is why the
larger precision \(D\) is used to control the unweighted error.

If \(v>2aL\), \lem{3} on \(HC\) after fixing all offsets of \(X\) bounds the whole discrepancy
by \(2p_C+\Delta\le 2^{-aL}\). Suppose henceforth \(v\le2aL\).

\subsection{Keeping the probability of untouched literals}\label{sec:4.1}

Fix a mask \(M_*\). Let \(Y=X\oplus O\), where the base row \(X\),
the offset \(O\) and the \(\delta_m\)-biased row \(D_*\) are mutually
independent. Let \(\pi\) consist of \(q_*\) linearly independent binary
forms supported on marked positions outside \(H,C\). Write \(v_1\) for
the number of marked literals, \(u_0=2^{-(v-v_1)}\), and
\(V=Y\oplus(D_*)_{M_*}\). Before sampling, fix any family
\(y\mapsto F_y\) of functions of modulus at most one on the formal
\(q_*\)-cube. Then
\begin{equation}\label{eq:8}
\begin{aligned}
 &\left|\E (HC)(V) F_Y(\pi(D_*))
    -\E (HC)(V) F_Y(U_{q_*})\right|\\
 &\hspace{20mm}\le 2^{q_*}\sqrt{(u_0+\Delta)(u_0\delta_m^2+\Delta)}
       \le 2^{q_*}(u_C 2^{v_1}\delta_m+2\sqrt\Delta).
\end{aligned}
\end{equation}
Here \(U_{q_*}\) is independent of all three rows. Both expectations
average over \(Y\), and both use the actual marked bits in \(HC\).
The bound is uniform over the family of functions. It need not hold
conditionally at each value of \(Y\).

To prove this, for any nonempty support \(E\) of a nonzero linear combination of the forms, set
\[
t(y)=\E_{D_*}\chi_E(D_*) (HC)(y\oplus(D_*)_{M_*}).
\]
Under a fair baseline each Fourier coefficient on support \(A'\) of \(HC\) gains the
multiplier \(\E\chi_{E\triangle(A'\cap M_*)}(D_*)\), of modulus at most \(\delta_m\) by
disjointness whenever that coefficient is nonzero. Thus \(\E_U t^2\le\delta_m^2 p_C\le
\delta_m^2 u_0\) by Parseval.

Expand \(t(Y)^2\) using two independent copies of \(D_*\), jointly
independent of \(X,O\). Fix the offset and both copies. Replacing
\(X\) by fair bits costs at most \(\Delta\) by \lem{3} on at most
six translated tests. Averaging back gives
\(\E t(Y)^2\le p_C\delta_m^2+\Delta\).
Moreover \(t(Y)\) vanishes unless \(Y\) satisfies the unmarked literals,
an event of probability at most \(u_0+\Delta\) by the same lemma.

In fact the prefactor in~\eqn{8} can be reduced. Expand \(F_Y\)
on the formal cube. The constant term cancels, and Parseval bounds
the sum of squared coefficients by one for every \(Y\). Write \(t_E\)
for the corresponding signed means. Cauchy--Schwarz first over the
nonconstant characters and then over the common event of satisfying
the unmarked literals bounds the discrepancy by
\[
 \sqrt{(u_0+\Delta)\sum_E\E|t_E(Y)|^2}
 \le \sqrt{(u_0+\Delta)(2^{q_*}-1)(p_C\delta_m^2+\Delta)} .
\]
When \(q_*=0\) the difference is zero. Otherwise \(p_C\le u_0\)
gives the first bound in~\eqn{8}. For the second, expand the product
under the square root and use \(u_0=u_C2^{v_1}\) and
\(u_0,\delta_m,\Delta\le1\).

\subsection{Units and the mask count}\label{sec:4.2}

Normalize each word by moving its zero-choice factors into a fixed final permutation,
conjugating subsequent choices accordingly. Explicitly, for current product \(C_0V\) with
fixed factor \(C_0\) and next letter \(A_x\), write \(A_x C_0 V=(A_0 C_0)(C_0^{-1} A_0^{-1}
A_x C_0)V\). The new zero letter is the identity. Discard positions where both
choices are the identity.

A \emph{unit} is one optional three-cycle or a maximal run of the same optional transposition,
whose effective input is a parity. Distinct units have disjoint nonempty bit sets. Write
\(m_i\) for their sizes across the list of words and
\[
W(p')=\sum_i\min(1,p'm_i).
\]
Call a unit \emph{touched} when the mask marks at least one of its bits.
The units are fixed before choosing a baseline. We evaluate the same
normalized words on every translated tape.

Let \(p_0=2^{-L}\), a comparison rate. For lists with at least \(L\) units take a crossing
\(W(p_{j-1})<T\le W(p_j)\). The first such crossing exists because \(W(p_0)\le n2^{-L}<T\) and
\(W(1)\ge L\). As \(p_j\le Bp_{j-1}\), each summand grows by at most \(B\).
Hence \(W(p_j)\le BT\), and
\[
p_j\le BT/L\le L^{-5/8}
\]
because each unit contributes at least \(p_j\). Except with probability at most \(2^{-2z_0}\),
between \(T/64\) and \(4BT\) units are touched and at most \(L\) of the \(v\) literals are
marked.

\paragraph{Concentration of the counts.} First use independent ideal marks of probability
\(p'=p_j\). At most \(BT\) units have \(p'm_i\ge1\). In the remaining units the touched count
is at most the total number of marked bits, of mean at most \(BT\).

For a lower bound retain
\[
m_i'=\min(m_i,\max(1,\lfloor1/(8p')\rfloor))
\]
representatives per unit. Their marked count \(Y_0\) has mean \(\mu\ge W(p')/16\ge T/16\). Let
\(Y_2\) count unordered pairs of marked representatives within the same unit. It has mean at
most \(\mu/16\) since each unit with at least two representatives satisfies \(p'm_i'\le1/8\).
A unit with \(v\) marked representatives contributes
\(v-\binom v2\le\ind_{\{v>0\}}\), so at least \(Y_0-Y_2\) units are touched. The count of marked literals has mean at most
\(2aL^{3/8}\le L/4\).

For each of the four counts, the ideal centered moment of even order
\(k\) from \sect{1.2} is at most
\[
(8k)^{5k} A^{k/2}
\]
with \(A=\mu\) for \(Y_0,Y_2\), \(A=BT\) for the number of marked bits in units with
\(p'm_i<1\) and \(A=L\) for literals.

In fact for a sum \(V_i\) of ideal marks of mean \(v_i\le1\), grouping repeated indices gives
\(\E V_i^j\le j^j v_i\). For either \(V_i\) or \(\binom{V_i}2\) the absolute centered moment
of order \(j\le k\) is at most \(2^j(2k)^{2j}v_i\). Use single bits as separate units for the
upper count and literals.

In the centered expansion only partitions without singleton blocks survive, at most \(k^k\)
partitions with at most \(k/2\) parts. A partition with \(l\) parts costs at most
\(2^k(2k)^{2k}(\sum_i v_i)^l\) and \(\sum_i v_i\le A\), \(A\ge1\).

For the real mask every product of distinct mark indicators specifies a subcube and has
expectation error at most \(\delta_m\). Each centered power, centered at its ideal mean, has
sum of absolute coefficients in the mark indicators at most \((2(n+1)^2)^k\). Thus its
expectation changes by at most one since \(P_0\ge4096k\).

The four failures \(Y_0<\mu/2\), \(Y_2>\mu/4\), upper count \(>3BT\) or literal count \(>L\)
each require deviation at least \(A/8\). Markov and \(A\ge T/16\) give total probability at
most
\[
(64k)^{8k} T^{-k/2}\le 2^{-kg/16}\le 2^{-2z_0}.
\]
For clarity, \(M\le g^2\) and \(\beta\le3g^2\) give
\(K<2^{10}g^2\), \(c_*<2^{14}g^2\), \(\nu<2^{31}g^2\),
\(d<2^{42}g^2\) and \(a<2^{54}g^2\).
Thus \(a,k,r,D\le2^{100}g^2\) for \(g\ge2^{20}\) and \(b\le g^2\).
In particular \(8\log(64k)+1\le g/16\) and \(2a\le L^{5/8}/4\).
These estimates give the asserted counts.

\subsection{Contraction and the recursion on interiors}\label{sec:4.3}

Averaging over a fair effective bit of a unit, with an optional parity sign, gives, up to an
overall sign, \((I\pm\rho(\sigma))/2\) where \(\sigma\) is its label. A three-cycle has
eigenvalues \(\exp(\pm 2\pi i/3)\), so both choices have norm at most \(\sqrt3/2<7/8\). A
transposition fixing point \(i\) gives the projection on \(\mathbb R u_i\) or its
perpendicular. Consider two transpositions fixing points \(i\) and \(k\)
respectively, with a fixed product \(V\) between them. Here \(k\) names
a point. The norm through the two projections is at most
\begin{equation}\label{eq:9}
c_0+(1-c_0)\ind_{\{V(i)=k\}},\qquad c_0=7/8.
\end{equation}
Indeed for distinct transported axes the absolute inner products between the indicated lines
are \(1/2\) or \(\sqrt3/2\).

Take two \emph{consecutive touched transposition units} in a word, with no other touched unit
between. The fair probability of the event in~\eqn{9} is at most \(1/2\). When \(i\ne k\) the
all-zero interior does not give the required transition. If \(i=k\), there is an intervening
unit that moves \(i\) since equal adjacent transpositions were combined, and choosing just
that unit gives a different transition. Thus the point transition is either impossible or has
a nondeterministic image.

At the first splitting of a point mass the maximum atom becomes \(1/2\), and all remaining
averages of permutations preserve that upper bound. This is a statement about the
unconditioned fair interior. We handle conditioning on \(H\) by~\eqn{8} and the induction
below.

Under a fully fair tape, if the total unit count is at least \(T\), then
\begin{equation}\label{eq:10}
|\E_U f|\le c_0^{(T-r)/2}.
\end{equation}
A parity not determined by the effective bits gives mean zero. Otherwise multiply the signed
averages. Each three-cycle contracts, and consecutive pairs in each uninterrupted
transposition run of units have distinct axes. If there are \(q\) cycles, at most \(q+r\) runs
leave one unpaired unit apiece. Counting the cycles as well gives~\eqn{10}.

\paragraph{Backward induction.} For \(0\le j\le J\) let the remaining tape be \(X\) plus the
masks and rows at rates strictly after \(j\), plus an arbitrary fixed offset. Retain the
restriction \(v\le2aL\) from just after~\eqn{7}. It is used in the marked-literal estimate of
\sect{4.2} and persists because the recursion changes only the list of words, keeping \(H,C\)
fixed. Under this restriction and \(W(p_j)<T\) we claim the discrepancy on the left of~\eqn{7}
with this tape is bounded by
\begin{equation}\label{eq:11}
(J-j+1)\left(2^{-z_0}p_C+u_C2^{-512hL}+2^{-2aL}\right).
\end{equation}
At \(j=0\) the size condition holds since \(W(p_0)\le n2^{-L}\). Then~\eqn{11} gives~\eqn{7}
in this range by \(J+1\le L+1\le2^{g+1}\). The case of more literals used only the direct
estimate above.

If there are fewer than \(L\) units,~\eqn{6} depends on at most \(L+1\) affine bits. Expand on
that cube. The discrepancy for a parity sign times \(HC\) is at most \(3\Delta\) by \lem{3},
as the sign is twice a parity indicator minus one, and the other rows may be fixed. The cost
\(3\Delta 2^{(L+1)/2}\) suffices. This covers \(j=J\). Using the larger direct cutoff \(L\)
here is what enforces the sparse-rate bound in \sect{4.2}.

Otherwise choose the first \(l>j\) with \(W(p_l)\ge T\). Fix
the intervening lower rate fields as an offset. The mask at \(l\) is independent. On a failing
mask the absolute contribution to the mean conditional on that mask is at most \(p_C+\Delta\),
by averaging \(X\) for each shift.

Fix a successful mask at rate \(p_l\). The mask determines which
units are touched. For \(\pi\) take their marked parities, adjoining
the marked part of the external parity in~\eqn{6} only if it increases
the rank. The unit supports are nonempty and disjoint, so a dependent
external form is their linear combination. In~\eqn{8} the offset \(O\)
consists of the fixed shift and the later masked rows. It is jointly
independent of \(X,D_l\), which are independent of one another.
Averaging over \(Y=X\oplus O\) and \(D_l\) with this mask fixed,
we pay for at most \(4BT+1\) forms and \(L\) marked literals. The cost is at most
\[
2^{4BT+1}\big(u_C 2^L\delta_m+2\sqrt\Delta\big).
\]
An independent external form makes the uniform toggle average vanish. Otherwise its sign
factors into a baseline sign and one-bit characters of the toggles. Thus~\eqn{9} applies,
regardless of the baseline parities. All untouched matrices have norm one.

If at least \(T/512\) cycles are touched, the absolute toggle average is at most
\(c_0^{T/512}\). Its contribution after multiplying by the actual \(HC\) and averaging is
bounded by \(c_0^{T/512}(p_C+\Delta)\) by \lem{3}.

Otherwise pair consecutive touched transpositions greedily within the runs separated by
touched cycles or word boundaries. There are at least \(T/256\) pairs, since their number is
at least \((T/64-2T/512-r)/2\). The interiors are disjoint and entirely untouched.

Using only the mask and the fixed words, choose the \(64r\) pairs of
least interior weight at rate \(p_l\), breaking ties by position before
observing \(Y\). Their \emph{total} interior weight is at most
\begin{equation}\label{eq:12}
\frac{64r}{T/256} BT=16384r B<T.
\end{equation}
An interior consists of whole units of the normalized word, so its weights are measured in
that same frame. Taking a sublist cannot increase the sum.

\paragraph{A convex combination of shorter tests.} The remaining factors
have norm at most one, so discarding their contractions gives an upper
bound. The product of the \(64r\) bounds~\eqn{9} equals the expected
indicator that every pair independently
selected with probability \(1/8\) satisfies its indicated point transition. This is an
auxiliary expansion with nonnegative weights summing to one. Fewer than \(r\) pairs are
selected with probability at most \(2^r(15/16)^{64r}\le 2^{-4r}\), by applying Markov to
\(2^{-N_s}\) for the selected count \(N_s\). The smaller subsets thus cost at most
\(2^{-4r}(p_C+\Delta)\). In all larger subsets retain only the first \(r\) requirements as an
upper bound.

The interiors use no marked bits and no coordinates of \(HC\). Fix the actual \(D_l\), which
still acts on \(HC\) in~\eqn{8}. What remains in each large subset is precisely the
expectation on the tape after rate \(l\) with a fixed offset. Use
\[
\ind_{\{V(i)=k\}}=\tfrac13+\tfrac23\langle u_k,\rho(V)u_i\rangle .
\]
The product expansion has absolute coefficient sum one. Each resulting list satisfies~\eqn{12}
and has at most \(r\) words. The fair requirements are independent and each has probability at
most \(1/2\). The upper bound is therefore \(2^{-r}p_C\) plus the right side of~\eqn{11} at
\(j=l\).

Since the subset weights sum to one, averaging charges the later error
only once. Neither the pairs nor the auxiliary subset reveal later randomness.

The relative costs from~\eqn{10}, bad masks, \(c_0^{T/512}\),
\(2^{-4r}\) and \(2^{-r}\) sum to at most \(2^{-z_0}\). Indeed \((7/8)^8<1/2\),
\(T/4096>4z_0\) and \(r=16z_0\). In the mixed comparison \(4BT+1\le L\) and \(P_0\ge4096h\),
so \(2^{4BT+1+L}\delta_m u_C\le 2^{-512hL}u_C\). All remaining absolute costs are at most
\[
4\Delta+2^{4BT+2}\sqrt\Delta+3\Delta\,2^{(L+1)/2}
                     \le 2^{-2aL}.
\]
This proves~\eqn{11} by backward induction and proves \lem{4}. \hfill\qedsymbol

\section{A shared input for two width-three computations}\label{sec:5}

Let \(F\) be a conjunction of ordinary three-state tests on at most \(M\) disjoint intervals.
Use a common list of programs for the two copies. Let \(H\) be a conjunction of at most two
two-live tests off these intervals. Define \(F_z(x)=F(x\oplus z)\). We allow different fixed
shifts in the tests of \(H\).

\begin{lemma}[Two translations]\label{lem:5}
For \(f=F_z\) or \(f=F_z F_{z'}\), with \(p=\E_U H\),
\begin{equation}\label{eq:13}
|\E H(S) f(S)-p\E_U f|
                              \le 2^{-c}p+2^{-\tau L}.
\end{equation}
\end{lemma}

The two evaluations use the same input. A bound on the law of each
terminal map separately would lose this dependence. Equal shifts
already give the single-copy case by Boolean idempotence.

A long word can offer many opportunities for a nonpermutation step.
We read only enough of its suffix to erase the start, sharing one
budget across words. Inside each retained piece we record exceptional
gaps between resets. Testing for the absence of additional gaps could
itself be expensive. We therefore extend the readout for each proposed
list to all inputs. The construction adapts the clean gaps of Peng and
Wu~\cite[Section~5.2, Lemma~5.2]{pwhit} and Kintali's backward scan and
literal weights~\cite[Sections~2.1--2.6]{kintali}.

\subsection{Forgetting the starts of several words}\label{sec:5.1}

In an ordinary three-state word call a layer with a nonpermutation option a slot. Choosing a
nonpermutation is a reset. A permutation at a slot is a skip, necessarily a unique choice if
possible. Other layers are pure.

Mark as dangerous a singleton slot admitting rank one, or an interval between two distinct
slots with possible rank-two resets at both ends and skips at all interior slots for which
some such choices and pure letters make the map constant. A marker is an inclusion-minimal
dangerous interval. Give it mass \(2^{-k}\) for \(k\) strictly interior slots, with \(k=0\) on
a singleton. Write \(\Lambda(I)\) for the sum of the masses of markers contained in \(I\).
Minimality is intrinsic under passage to any subinterval containing the marker.

A marker of mass \(z\) makes the map constant with probability at least \(z/16\). For two
ends, the image pair of the first reset collapses if the point missing from it is transported
to the singleton-fiber input of the second. With the skips fixed, any attainable point
transition has probability at least \(1/4\). To prove that fact, follow the support of a point
under fair binary permutations. At a step it is the union of two permuted copies. Without
growth the supports agree, so the smallest positive mass cannot decrease. With growth the loss
is at most a factor two, and there are at most two growth steps.

Specifying the two ends costs at most another factor four. A singleton is immediate.

Markers have distinct starts and distinct ends by minimality. At most three cross any cut
between layers. Indeed record on each two-ended witness the transported missing point at the
cut. For two equal records one could splice the later start with the earlier end, giving a
strictly smaller dangerous interval. The order of ends agrees with the order of starts by
noncontainment. The splice witnesses existence, so its two parts may
come from different input tapes.

At a layer at most three earlier markers cross the cut immediately
before it and at most one marker starts there. Thus greedy interval
coloring uses at most four colors, even counting shared endpoints. Taking
a color of mass at least \(\Lambda(I)/4\) gives disjoint independent
witnesses. We retain a little slack in the exponent below. In particular
\begin{equation}\label{eq:14}
\Pr_U[\text{map on }I\text{ nonconstant}]\le e^{-\Lambda(I)/80}.
\end{equation}

\paragraph{A common budget for suffixes.}

Write the target \(f\) as the product of \(m\le M\) Boolean factors \(f_i\), one per interval,
combining both translations when present. In each word let \(I_{i,0}\) be the empty suffix.
For \(j=1,2,\ldots\) take the shortest suffix \(I_{i,j}\) with \(\Lambda(I_{i,j})\ge1024j\),
taking the whole word if no such suffix exists. Stop upon first taking the whole word, at
index \(l_i\). Adding one layer on the left adds at most one marker, so these suffixes are
nested and \(\Lambda(I_{i,j})\le1024j+1\). They do not depend on the translations.

Evaluate \(f_{i,j}\) using this suffix from a fixed start at its left boundary, using the true
start at \(l_i\) and the same conventions for both copies. The empty suffix uses a fixed
terminal state. Empty original words can be removed by evaluating them directly.

Put \(D_{i,0}=f_{i,0}\) and \(D_{i,j}=f_{i,j}-f_{i,j-1}\) for \(1\le j\le l_i\). These signed
factors have modulus at most one. Each nonzero index \(j\) requires that at least one
translated map on \(I_{i,j-1}\) be nonconstant for its difference to be nonzero. Denote the
indicator of this necessary condition by \(A_{i,j}\), using the constant one for \(j=1\).
Since \(j-1<l_i\),~\eqn{14} gives
\[
\E_U A_{i,j}\le 2\exp(-1024(j-1)/80).
\]
The same necessary condition holds for \(f_i-f_{i,j-1}\).

Expand the product of the telescopes \(f_i=\sum_{j=0}^{l_i}D_{i,j}\) in interval order,
retaining terms with total index at most \(K\). At a partial sum \(s\le K\) the unexpanded
tail of the next factor, if present, is exactly \(f_i-f_{i,K-s}\), with crossing index
\(K-s+1\). Leave later factors intact on this branch. Here and below the crossing is used only
when its index is at most \(l_i\). The absolute remainder is bounded by the sum of products of
the \(A_{i,j}\) for the positive indices through each first crossing, whose total index is
\(K+1\). Even one positive index can cause the crossing. If \(r_+\)
indices are positive, the exponent in their product involves
\(\sum_{j_i>0}(j_i-1)=K+1-r_+\ge K+1-M\).
By independence on disjoint intervals its fair expectation is at most
\[
2^M\exp(-1024(K+1-M)/80).
\]
There are at most \(2^{K+M+2}\) retained terms and majorants together, by counting vectors of
nonnegative indices of sum at most \(K+1\) with zeros appended after a crossing. For a
crossing the final positive index identifies its interval.

Each retained term is a bounded function of maps on at most \(M'=2M\) disjoint pieces, each
with one or two translations. Split a longer suffix at the start of its predecessor to recover
both maps. Each majorant has the same description. The total marker mass on these pieces,
counted once before translation, is at most
\[
1024(K+1)+M .
\]
Indeed splitting can only remove contained markers, since minimality is intrinsic. The use of
a single budget is important here. Giving each word its own full budget would multiply this
estimate by the number of words.

For every such function \(f^*\) of modulus at most one, including signed products, we will prove
\begin{equation}\label{eq:15}
|\E H(S) f^*(S)-p\E_U f^*|\le 2^{-c_*}p+2^{-128hL}.
\end{equation}
Then~\eqn{13} follows by applying~\eqn{15} to all retained terms and majorants, using the
fair expectation of the latter under both laws as well. Explicitly the total is at most
\[
\begin{aligned}
 &2^{K+M+2}\left(2^{-c_*}p+2^{-128hL}
       +2p\,2^M\exp(-1024(K+1-M)/80)\right)\\[-2pt]
 &\hspace{20mm}\le 2^{-c}p+2^{-\tau L}.
\end{aligned}
\]
Here \(K\ge4(c+M+10)\), \(c_*=8(K+c+2M+10)\) and \(K+M+2\le hL\). No erasure probability under
the generator is assumed.

\paragraph{Exceptional gaps on the retained pieces.}

Add virtual resetting endpoints to each retained word. The successive realized resets
including the endpoints delimit gaps. A gap is exceptional if incident with a virtual endpoint
or containing a marker, with both real ends counted. Its candidate occurrence indicator
requires skips in the open interior and resets at real ends. It is a cylinder, since a
compulsory reset needs no literal. For a candidate \(e'\) write \(k_{e'}\) for the number of
interior slots. Within a piece \(I\),
\[
\sum_{e'}2^{-k_{e'}}\le 4+32\Lambda(I).
\]
A virtual end has at most one candidate of each length. Charge each internal candidate to a
contained marker. Extending it by \(i,j\) slot distances adds at least \(i+j-1\) interior
slots beyond the marker count, even for a singleton. The multiplier is at most
\(\sum_{i,j\ge0}2^{1-i-j}=8\). Omit impossible candidates. Thus the candidate sum across both
translated lists is at most \(8M'+64(1024(K+1)+M)\le\nu\).

Let \(\mathcal A(x)\) be the actual exceptional candidates, with their word and copy
identifiers, and \(N_0=|\mathcal A(x)|\). On a single copy any simultaneously possible
selection has disjoint open slot interiors. Its probability is at most the product of their
\(2^{-k_{e'}}\) factors. For copy \(j\) with count \(n_j\) and candidate sum \(\nu_j\),
expanding \(\prod_{e}(1+(s-1)\ind_{e\ {\rm occurs}})\) gives \(\E s^{n_j}\le\exp((s-1)\nu_j)\)
for \(s\ge1\). Applying Cauchy--Schwarz between copies with \(s=t^2\) gives for \(t\ge1\)
\begin{equation}\label{eq:16}
\E_U t^{N_0}\le \exp((t^2-1)\nu).
\end{equation}
This estimate allows the two copies to share arbitrary numbers of prescribed bits.

\subsection{What can be read from a proposed list}\label{sec:5.2}

A list \(A\) is feasible if it is the entire list of exceptional gaps
on some input. For a function of the retained maps of modulus at most
one, we construct \(f_A\) of modulus at most one agreeing with the
function whenever the actual list is \(A\). Set \(f_A=0\) for an
infeasible list.

For a feasible list we describe the extension once for that list, without reference to larger
lists used later. At a recorded gap, read both reset labels where real, use the prescribed
interior skips and take the product of all intervening permutation factors. This is one
permutation word, allowing constants between its pure positions. Apply a shared reset once.
Virtual ends give the exterior portions.

\paragraph{The bridge between two gaps.} Call a gap \emph{clean} if it is
not exceptional. Between the distinct bounding resets of consecutive
recorded gaps lies a bridge. When the list is correct, all actual gaps
in the bridge are clean. Fix its two
reset labels. Both resets have rank two, since an incident clean gap cannot contain a
singleton marker. From the first image pair through the second reset the map is a bijection
onto the second image pair. Indeed, up to the first collapse the two surviving points are
the entire image pair of the most recent rank-two reset, transported
by permutations. A collapse at the next reset would give a dangerous
gap and hence a contained marker. This conclusion holds for
\emph{every} assignment with no exceptional gap inside that bridge.

A single affine bit specifies the orientation of this bijection.
Work in one translated copy and encode an optional skip as one.
Replacing a skip by a reset subdivides a marker-free gap into
marker-free gaps. Choices at pure layers and labels of compulsory resets are unrestricted.
Consequently the domain is a union of coordinate subcubes through the same origin, using the
skip convention.

On each such cube the output bit from one given point of the starting pair is affine. To see
this, at each boundary identify states defining identical Boolean suffix functions on the
remaining cube, labeling the final pair by opposite bits and assigning any other final state
arbitrarily. Every reachable pair has complementary suffix functions because the two outputs
must always differ. With at most three states there can be only one unordered pair of
complementary function classes. Fix labels for it at each boundary. Restricting a suffix
function to the next bit preserves equality and complementarity, so the next bit induces a
swap or identity on these classes depending just on that bit. Composing gives the affine
assertion.

Write \(a(x)\) for the orientation bit on this domain.
Put \(b_j=a(e_j)\oplus a(0)\) for every unit vector in the domain and \(b_j=0\) for
unused coordinates. On each of the subcubes the affine function is necessarily
\[
a(0)\oplus\bigoplus_j b_j x_j .
\]
Indeed its free unit vectors and its origin determine it, and their values come from the same
bridge map on all overlaps. This supplies one extension even though the union of the subcubes
need not itself be a cube. Undoing the skip convention preserves affinity.
The bridge starts just after its left reset and includes its right reset.
The next recorded gap therefore starts from the right image pair.
If the gaps share a reset, apply it once and omit the bridge.

These rules specify \(f_A\), with arbitrary defaults for infeasible
endpoint labels. Extend each bridge on its own copy first, using
the origin in that copy's skip coordinates. Only then impose the other
copy's conditions. No common origin for both copies is needed.
When a larger list \(I\supseteq A\) is required to occur, branch on
its real endpoint choices and substitute these and its interior
literals into that same extension. Substitution preserves affinity
even if the restricted cube misses the original domain entirely.
Thus the extension for \(A\) is independent of the larger list \(I\),
as needed for inclusion--exclusion.
Each recorded permutation word then has constants at the slot
positions. In each copy the recorded word spans are disjoint apart from fixed ends. There are
at most \(|A|\) such products and at most \(|A|\) bridge bits, up to harmless empty intervals.
All prescribed bits may be removed from the readouts.

\subsection{A common sign in a pair of permutation computations}\label{sec:5.3}

Split the recorded spans at every start and end in the two copies, using half-open spans of
the interior positions. On any common piece the two permutation products use the same
underlying pure layers, possibly with labels flipped, and only constants at slots. This holds
because the copies come from the same program, both treat a slot in a recorded interior as a
skip, and all specified bits have been substituted.

Collect the constant factors by normalizing the zero letters, storing the final constants
separately. The two resulting choices at each position have the same sign in the two words.
Indeed the optional sign is the ratio of the two letter signs of the original pure layer,
unchanged by flipping or conjugating. Fixed letters normalize to identities. For pieces used
once duplicate that product.

Write the action on \(\F_3\) as \(y\mapsto \epsilon y+t\) with \(\epsilon=\pm1\). A normalized
product pair therefore has data \((\epsilon,t_1,t_2)\). For each \((\alpha,\alpha')\in\F_3^2\)
the pair maps to a single \(S_3\) word with data \((\epsilon,\alpha t_1+\alpha' t_2)\). This
respects multiplication since the two signs agree at each letter.

The common sign is an affine parity sign. For a bounded readout use the Fourier basis
\[
\epsilon^j\exp(2\pi i(\alpha t_1+\alpha' t_2)/3),\qquad j=0,1
\]
on \(\{\pm1\}\times\F_3^2\) with its componentwise group law.
This expansion uses only the product set, irrespective of the
composition law for the maps. The coefficients have modulus at most one. The phase is
the value at the image of \(0\) under that single word of a function on three points.
Expanding in three point indicators and using the identity at the end of \sect{4.3} costs at
most three in absolute coefficient sum.

Unattainable data can be assigned zero. Expanding jointly on all pieces and all formal bridge
bits therefore gives terms of type~\eqn{6}, with arbitrary parity, even if a bridge bit uses
positions of a word in the other copy.

With \(|I|\le d\), there are at most \(4(d+M'+1)\) pieces and at most \(2(d+M'+1)\) affine
bits. There are at most \(18\) characters per piece, each costing at most three after
projection, and each extra bit costs at most two. The total absolute coefficient sum for a
bounded readout is at most \(2^{40(d+M'+1)}\) by these bounds. There are fewer than \(r\)
words in each resulting term.

Although the formal coefficients may be complex, the point-indicator expansion leaves only
real functions of type~\eqn{6}, so the triangle inequality with the complex coefficient moduli
applies. This reduction uses the common sign of paired letters. A separate test of the binary
sign and the ternary sum would not justify it.

\subsection{Summing with literal probabilities}\label{sec:5.4}

Write \(C_I\) for the indicator that all candidates of a sublist \(I\) occur. It is a cylinder
or zero. For the function \(f^*\) of the retained maps, use
\begin{equation}\label{eq:17}
P_*=\sum_{|I|<d} C_I\sum_{A\subseteq I}(-1)^{|I|-|A|}f_A ,
 \quad |f^*-P_*|\le (1+3^d)\binom{N_0}d .
\end{equation}
Indeed without truncation the coefficient of \(f_A\) on a tape is zero unless \(A\) is the
entire actual list, when it is one. If \(N_0\ge d\), use \(\binom{N_0}j\le\binom{N_0}d\binom
dj\) for \(j\le d\). By~\eqn{16} with \(t=8\) the fair expectation of the majorant is at most
\[
(1+3^d)7^{-d}\exp(63\nu)<2^{-c_*-10}.
\]

Multiplication by \(H\) gives the additional factor \(p\) in the fair mean. Under \(S\) the
majorant mean differs from that by at most \((1+3^d)2^{6dL}\Delta\). Indeed \(HC_I\) uses at
most three two-live tests after fixing the additive shifts of \(X\), and there are at most
\(2M'(n+2)^2\le 2^{6L}\) candidates.

For each nonzero \(C_I\) branch into disjoint cylinders \(C'\) specifying reset endpoint
labels. Their fair probabilities sum to \(\Pr_U(C_I)\). All their literals are outside \(H\)
and can be substituted out of the readouts. Apply~\eqn{7} using \(C'\) for \(C\). Both the
term proportional to \(p\) and the \(2^{-256hL}\) term can be summed using
\[
\sum_{|I|<d}2^{|I|}\sum_{C'\subseteq C_I} u_{C'}
 =\E_U\sum_{j<d}2^j\binom{N_0}{j}
 \le\E_U 3^{N_0}\le e^{8\nu}.
\]
Here the inner sum runs only over the endpoint partition of \(C_I\). The factor \(2^{|I|}\)
counts the choices of \(A\) in~\eqn{17}.

The unweighted \(2^{-aL}\) term instead pays for at most \((d+1)2^{6dL}8^d\) terms. For each
size \(j<d\) there are at most \(2^{6jL}\) sublists, \(2^j\) subsets and \(2^{2j}\) label
choices at the real ends. With \(W_*=40(d+M'+1)\) the discrepancy for \(HP_*\) is at most
\[
2^{W_*}\left[e^{8\nu}(2^{-a}p+2^{-256hL})
                  +(d+1)2^{6dL}8^d2^{-aL}\right].
\]
To check the slack, \(W_*+12\nu+c_*+10\le a/2\), \(W_*+12\nu+10\le hL\),
\(6d+W_*+5d+128h+10<a\) and \(D>100a\).

The binary logarithm of the fair truncation cost before multiplying by \(p\) is at most
\(1-d\log(7/3)+91\nu<-c_*-10\). Adding both truncation costs now proves~\eqn{15} and hence
\lem{5}. \hfill\qedsymbol

\section{Retaining the excursion probability under averaging}\label{sec:6}

We first average over the indexed tree with \(S\) fixed. Our target
is the mean over \(S\) of the absolute conditional error. This lets
the incoming state at a cut depend on \(S\). The comparison for two
translations in \lem{5} controls the square of the conditional mean.

Let \(E\) be one two-live test, possibly the concatenation of tests on disjoint intervals, and
let \(F\) be a conjunction of at most \(M\) disjoint ordinary three-state tests off those
intervals. No independence is presumed for the generator's outputs there. Write \(p=\E_U E\),
\(\mu=\E_U EF=p\E_U F\) by disjointness, and
\(A(x)=\E_Z (EF)(x\oplus Z)\). We claim
\begin{equation}\label{eq:18}
\E_S |A(S)-\mu|
                      \le 2^{2-c/2}p+2^{2-\tau L/2}.
\end{equation}
For a fair base \(U\), averaging over \(Z\) multiplies every nonconstant
Fourier coefficient of \(EF\) by a number of modulus at most \(\Delta\).
Since \(\E_U(EF)^2\le p\), Fourier orthogonality gives \(\E_U(A(U)-\mu)^2\le\Delta^2 p\) by \lem{2}.

The first moment at \(S\) differs from that at \(U\) by at most \(2^{-c}p+2^{-\tau L}\), by
fixing \(Z\) and using \lem{5}.

For the second moment use two independent \(Z,Z'\) and apply the same lemma with \(H=E_Z
E_{Z'}\) (here the subscripts denote translates). The relative term must use the probability
of the \emph{intersection}. Its average is
\[
\E_{Z,Z'}\Pr_U[E(U\oplus Z)=E(U\oplus Z')=1]
        =\E_U(\E_Z E(U\oplus Z))^2
        \le p^2+\Delta^2p .
\]
This is again Parseval, now just for \(E\). Thus
\[
\E_S(A(S)-\mu)^2
 \le \Delta^2p+2^{-c}(p^2+\Delta^2p)+2^{-\tau L}
                 +2\mu(2^{-c}p+2^{-\tau L}).
\]
Since \(0\le\mu\le p\le1\), this is at most \(2\Delta^2+3\cdot2^{-c}p^2+3\cdot2^{-\tau L}\).
Now \(D\ge\tau/2\), so Cauchy--Schwarz and the square-root bound for a sum give~\eqn{18},
including \(p=0\). Using the single-event probability in place of the intersection would have
left a term proportional to \(\sqrt p\).

\section{A signed expansion about two distinguished states}\label{sec:7}

We now locate the excursions described in \sect{1.1}. The two distinguished
states will be chosen by running the program on fair bits. The signed
expansion itself will hold separately on every input.

For a row-stochastic matrix \(T'\) on four states let
\[
\kappa(T')=\max_{i,j}\|T'(i,\cdot)-T'(j,\cdot)\|_{\TV},
  \qquad \|x-y\|_{\TV}=\tfrac12\|x-y\|_1 .
\]
For probability rows \(x,y\), decomposing their difference into positive and negative parts
shows \(\|(x-y)T'\|_{\TV}\le\kappa(T')\|x-y\|_{\TV}\). Thus the coefficient is
submultiplicative and bounds forgetting of the initial law.

On an interval \(I\) let \(T_I\) be the fair expected transition matrix and let \(Q_I(s)\) be
the mean on that interval using \(s\oplus Z\) with \(s\) fixed. The row \(Z\) is always
marginalized from the same length-\(n\) construction. Use the constant \(\gamma=1/1024\).

\begin{lemma}[Separated transition rows]\label{lem:7}
If \(\kappa(T_I)\ge1-\gamma\), then for any fixed start \(v\) and terminal set \(C'\),
\begin{equation}\label{eq:19}
\E_S |Q_I(S)(v,C')-T_I(v,C')|\le2^{-\beta}.
\end{equation}
\end{lemma}

\subsection{The excursion budget}\label{sec:7.1}

Number the boundaries locally from \(0\) to \(m\). Choose two starts and a terminal set \(C\)
witnessing the coefficient by the positive part of their row difference. The first start has
fair probability at least \(1-\gamma\) of reaching \(C\) and the second at most \(\gamma\).
This witness need not use \(v\) or \(C'\).

At every boundary \(t\) choose \(A_t,B_t\) to be most probable states under the first and
second starting processes respectively. Each has mass at least \(1/4\) in its own process.
Ties are resolved deterministically. If \(u_t(x)\) is the fair suffix probability for \(C\),
then
\[
u_t(A_t)\ge1-4\gamma,\qquad u_t(B_t)\le4\gamma .
\]
In particular these are two different states at every boundary. A fair path started at any
\(A_t\) hits a later \(B_s\) with probability at most
\[
q_*=\frac{4\gamma}{1-4\gamma}=\frac1{255}.
\]
Indeed condition on the first such hit, after which the chance of missing \(C\) is at least
\(1-4\gamma\). Interchanging the two roles gives the symmetric bound.

For a side \(i\in\{A,B\}\) write \(\bar i\) for the other side. Define \(E^i_{t,s}\), \(t<s\),
to be the event on bits \((t,s]\) that the path from \(i_t\) avoids \emph{both} distinguished
states strictly between \(t\) and \(s\), and reaches \(\bar i_s\) at \(s\). These are two-live
tests because the first step starts at a specified point, each interior boundary allows at
most two states and the last step tests a prescribed point. For one step it is just a test of
one bit.

We have the uniform bound
\begin{equation}\label{eq:20}
W=\sum_{i,t<s}\Pr_U(E^i_{t,s})
                 \le \frac{8q_*}{1-q_*}<\frac1{16}.
\end{equation}
For the \(A\) terms run the first starting process. The expected number of changes of side in
its sequence of visits to the distinguished states is at most \(\sum_{j\ge1}q_*^j\) by
conditioning at successive first opposite visits.

For each \(A\) to \(B\) change its last \(A\) and next \(B\) specify exactly one excursion.
The expected count of those changes is
\(\sum_{t<s}\Pr[\text{at }A_t]\Pr_U(E^A_{t,s})\), by independence of the future under fair
input. Each prefix probability is at least \(1/4\). Repeat with the second starting process
for \(B\) to \(A\). This proves~\eqn{20}. Counting all unweighted possible departure times
without the most-probable-state condition would lose this bound.

\subsection{A pointwise signed identity}\label{sec:7.2}

For a starting time \(j\), side \(i\) and state \(x\ne\bar i_j\), simulate the actual program
on the three states excluding \(\bar i_t\) at each boundary, redirecting every transition to
\(\bar i_t\) instead to \(i_t\). Call this process \(R^i\) and call such a redirected
transition a flag. The whole process still reads the given input. Write \(F_{j,x}\) for the
actual Boolean terminal answer starting there, \(F^i_{j,x}\) for its rerouted version and
\(L^i_{j,x,s}\) for the indicator of a flag at time \(s\) on the rerouted path. For every
tape,
\begin{equation}\label{eq:21}
F_{j,x}=F^i_{j,x}+
   \sum_{s>j} L^i_{j,x,s}
       \big(F_{s,\bar i_s}-F_{s,i_s}\big).
\end{equation}
Let \(H_s\) be the answer after rerouting the first \(s-j\) steps and
running the original suffix. Then \(H_{s-1}-H_s\) is zero unless
step \(s\) raises a flag. On a flag, the two hybrids continue from
\(\bar i_s\) and \(i_s\), respectively, on the same future tape.
Earlier flags are allowed. Summing these differences gives~\eqn{21}.

Split \(L^i_{j,x,s}\) by the last visit of \(R^i\) to \(i_t\) before \(s\). Its terms are exactly
\begin{equation}\label{eq:22}
\ind_{\{R^i\text{ from }(j,x)\text{ is at }i_t\}}
                    E^i_{t,s},\qquad j\le t<s.
\end{equation}
If \(x\) is one of the two undistinguished states, also include the event of starting there
and avoiding both distinguished states up to but excluding \(s\), then reaching \(\bar i_s\).
This is again two-live, and its probabilities summed over \(s\) are at most one since these
are disjoint first visits.

To verify the split, a prior redirect necessarily lands on \(i_t\), so after the last such
visit and before the flag the rerouted and actual steps agree. Conversely~\eqn{22} forces that
last visit and the flag. Its two factors are on disjoint intervals, the first being an
ordinary three-state test.

Start with any allowed side at boundary zero, choosing its own side if the start is
distinguished. Expand~\eqn{21} recursively with the split~\eqn{22}.

After a flag use the side of the corresponding new starting point in each of the two signed
continuations. Thus the extra no-prior-visit alternative is possible only for the first flag.
Stop when \(h\) flags have been specified, leaving the actual answer at that depth unexpanded.
The process is a finite identity even if the end of the interval occurs earlier.

Every completed term at depth \(j<h\) is, up to sign, \(EF\) as in~\eqn{18}. There are \(j\)
successive two-live excursions and at most \(j+1\) ordinary three-state portions (the reaches
and the final rerouted answer). They occupy disjoint input segments. Empty reaches are
constants. A remainder term is bounded pointwise in absolute value by the indicator \(E\) of
its excursions alone. Importantly, we will not need to estimate a three-state computation on
an excursion's coordinates.

\subsection{Summing the errors}\label{sec:7.3}

At depth zero the excursion probability is one. At depth \(j\ge1\) the sum of the fair
probabilities of the excursion indicators, counting signed branches with absolute
multiplicity, is bounded by
\begin{equation}\label{eq:23}
2^j(1+W)\frac{W^{j-1}}{(j-1)!}.
\end{equation}
The first choice costs at most \(1+W\). Each subsequent excursion comes from the common list
in~\eqn{20}. They are distinct, their half-open intervals \((t,s]\) are disjoint, and their
order is forced. If their side restrictions are dropped, any unordered collection is counted
at most once for a fixed sequence of continuation choices.

All \((j-1)!\) permutations of that collection occur in the expansion of \(W^{j-1}\) with the
same product weight. The two signs at each flag account for \(2^j\). The product weights are
the fair probabilities by disjointness. For example, at depth three
the two intervals after the first flag may occur in only one of the
two orders counted by \(W^2\), even when the second flag is followed
immediately by a departure. The sum over \(j<h\) is less than four, even without
the factorial, using \(W\le1/16\).

There are at most \(\sum_{j=0}^h(4(n+1)^2)^j\le2^{8hL}\) terms through depth \(h\).

Apply~\eqn{18} to each completed term. For the remainder use~\eqn{23} at \(h\) under the fair
law. For the generator the same upper bound gains at most \(2^{8hL}\Delta\) by \lem{3} on the
concatenated excursions with all additive shifts fixed. No independence between the generated
excursions is used. The averaged conditional absolute error in~\eqn{19} is thus at most
\[
4\cdot2^{2-c/2}+2^{8hL}(2^{2-\tau L/2}+\Delta)
       +\frac{4(1+1/16)}{8^{h-1}(h-1)!}<2^{-\beta}.
\]
The last inequality uses \(c=64\beta\), \(\tau=64h\), \(\beta\le h(3+\log h)\) and the
defining inequality for \(h\). This proves \lem{7}. \hfill\qedsymbol

\section{Removing the prefix}\label{sec:8}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The seed calculation is in \sect{1.2}, and \sect{2.2} covers the ordinary tree.
On the main branch we work from the right because this keeps the
terminal column fixed. Enough contraction makes the starting distribution
immaterial. Between contractions we invoke \lem{7}.

Take the shortest suffix whose fair matrix has \(\kappa\le1-\gamma\)
and repeat on the remaining prefix. Stop after \(m_*=2048(b+8)\)
completed pieces or when no such suffix remains. In the latter case keep the final unscanned
part as well.

Split each completed piece into its first letter and its remaining suffix, omitting empty
parts. By minimality every remaining suffix has coefficient \(>1-\gamma\). The final unscanned
part in the exhaustion case also has this property if nonempty. Thus the retained suffix has
at most \(2m_*+1\) parts, each either a single letter or covered by \lem{7}. For a single
letter the conditional error for any row and terminal set is at most \(\Delta\) by \lem{2}. If
an arbitrary prefix was left out, the fair transition across the retained suffix has
coefficient at most
\[
(1-\gamma)^{m_*}\le e^{-\gamma m_*}\le2^{-b-8}.
\]

Fix \(S\) and separate \(Z\) at the retained boundaries, including the prefix boundary if
present. \lem{2} costs at most \(12L\lambda\) per cut. At each separation the already
independent exterior may be fixed. The resultant conditional transition is the product of the
\(Q_I(S)\), preceded possibly by the state law from the omitted prefix on its own marginal.

Replace retained factors by \(T_I\) \emph{from the right}. The column from the fair future has
entries in \([0,1]\) and is independent of \(S\). It is a convex combination of Boolean
terminal columns (use a uniform threshold). The incoming row is a probability law possibly
depending on \(S\). Bound by the sum over the four possible starts and use~\eqn{19}. This
costs at most \(4\cdot2^{-\beta}\) per part after averaging over \(S\). The remaining prefix
distribution can be replaced by the fair one by the coefficient bound, or there was no omitted
prefix.

The total error is at most
\[
(2m_*+1)(12L\lambda+4\cdot2^{-\beta})+2^{-b-8}<2^{-b}.
\]
Indeed \(12L\lambda\le2^{-\beta}\) and \(5(4096(b+8)+1)\le 2^{\beta-b-3}\). All steps are
absolute-error or signed two-sided comparisons. In particular no successful path,
test-specific offset or choice of cut is encoded in a seed.
\end{proof}

\section{Comparison with related generators}\label{sec:9}

Even full information about a single terminal transformation can
miss the joint event in~\eqn{13}. The distinctions that matter here
are the number of evaluations on the same input and the way their
probabilities enter the error.

\subsection{Laws of transformations, hitting and spectral expansion}\label{sec:9.1}
At ordered width three, Meka, Reingold, and Tal~\cite[full version, Theorem~1]{mrt}
give seed length
\(\widetilde O(\log(n/\varepsilon))+O(\log n\log(1/\varepsilon))\).
Kintali~\cite[Theorem~1]{kintali} obtains
\(O(\log(2n)\log(2/\varepsilon))\) for arbitrary ordered width-three
tables and \(0<\varepsilon\le1/2\). The treatment of singular layers, literal probabilities and
signed contractions in Sections~\ref{sec:4} and~\ref{sec:5} draws on
that work. Peng and Wu~\cite[Part I, Theorems A and B]{pwthree}
give logarithmic seeds at fixed error for unknown-order width three
and for read-once products in a fixed finite group. Their Part II,
Theorem~1 approximates the full three-state transformation in total
variation to \(L^{-A}\) in every order with \(O_A(L)\) bits.

Regularity also makes a difference at width four.
Braverman, Rao, Raz, and Yehudayoff~\cite{brry} give a seed bound of
\(O(L(\log(2L)+\log(1/\varepsilon)))\) at fixed regular width.
In the regular case of~\cite[Part IV, Theorem~2]{pwthree}, each
output state has total indegree two across both letters. This allows
individual collisions but rules out a common reset to one state.
The finite-monoid result there also has a restriction. In the full
transformation monoid \(T_4\) take the idempotents \(e=(1,2,1,2)\) and
\(f=(4,3,3,4)\), in image notation. Both have rank two, as does
\(f\circ e\), but \(f\circ e\) interchanges \(3\) and \(4\).
They violate the idempotent condition of Part IV, Theorem~1,
since the two-sided ideal of a transformation in the full monoid
consists of all maps of at most its rank. Indeed composition cannot
raise rank, and a map of smaller or equal rank factors through it
by choosing one preimage for each required label.

A transformation law controls acceptance for every fixed start.
In~\eqn{13} two translations of the same program share the input,
and the probability of a third event scales the error. Multiplying
the two marginal laws would discard precisely this dependence.

The order of permutation factors matters too.
Kintali~\cite[Theorem~1]{mz} constructs one source with small binary
bias and small discrepancy for each residue of every linear sum
modulo three, relative to fair input. An ordered three-state permutation
program accepts the XOR of two independent copies with probability one
but accepts a fair input with probability close to \(1/3\).
The common sign in \sect{5.3} permits us to keep
the order of the factors.

\paragraph{Hitting and error reduction.}
At width four, Doron and Hoza~\cite[Theorem~1.5]{dh} show that a
\(1/n\)-error generator for ordered width-six permutation programs
using \(\widetilde O(\log^c n)\) bits, \(1\le c<2\), implies an
ordered width-four hitting set with seed length
\(\widetilde O(\log^c n+\log n\log(1/\varepsilon))\).
Their Theorem~1.6 starts with generators for ordered width-six
permutation programs at every error \(\delta\in(0,1)\). For
\(0<\varepsilon<1/\log\log n\), it gives two-sided fooling at
ordered width three using the seed length at
\(\delta=\varepsilon^{C\log\log(n/\varepsilon)}\) plus
\(\widetilde O(\log(n/\varepsilon))\) bits, for an absolute \(C>0\).
Krak~\cite[Theorem~1.5]{krak}
hits ordered width-four programs of density above \(\varepsilon\)
for \(n\ge4\) and \(0<\varepsilon<1\) with
\(O(L^{3/2}\sqrt{\log(2L)}(1+\log(1/\varepsilon)))\) bits.
Peng and Wu~\cite[Theorem~1.1]{pwhit} give \(O_c(L^{3/2})\) bits for
hitting at density at least \(n^{-c}\) for fixed \(c>0\). Each hitting result
guarantees at least one accepting seed. Theorem~\ref{thm:main}
estimates the fraction that accept.

\paragraph{A limitation of spectral estimates.}
For power-of-two lengths, Hoza and Lv~\cite[Theorem~8]{hl} obtain
an \(\Omega(\log^2 n)\) seed lower bound under a family-wide premise.
For specified spectral parameters \(\Lambda\), \emph{every} member of
\(\mathrm{INW}^{\oplus t}(\Lambda)\) must fool ordered width-three
programs at error \(0.99\). We use spectral estimates at selected
cuts. The parity estimate also uses the specific indexed polynomials
of \sect{2.2}, and~\eqn{1} adds independent rows. Neither of the
entropy bounds below assumes a guarantee for a family of expanders.

\subsection{A four-state path outside a restricted theorem}\label{sec:9.2}
The unsigned research note hosted by Hoza~\cite{narrow} states a
two-live survival estimate in Result B. Result C proposes a width-four
hitting set with \(O(L\log^2(2L)+L\log(1/\varepsilon))\) seed bits.
Separately, Theorem D on p.~7 states a seed bound \(O_{w,t,A}(L^2/\log L)\) and
error \(2^{-\Omega(L^{2/3})}\) for fixed width under a condition on
every positive-probability path through the children of every internal
node. Its example on p.~10 outside this condition uses five states.
A literal prefix and a counter give a four-state example.

Write \(r=\max\{2,\lfloor L^{1/3}\rfloor\}\) and \(H_0=L/r\).
Fix the note's integer \(t\ge1\) and real \(A\ge0\). Pad by identities
to the least power \(N'\) of \(r\) at least \(n\). Since \(n\le N'<rn\),
the first child of the root lies wholly in the original input. Its
children have length \(N'/r^2\ge n/r^2\). Use that child as parent. In
\(j=\lfloor\sqrt r\rfloor>t\) of its children, require
\(\lceil2H_0\rceil\) specified ones followed by Hamming weight zero
modulo three on \(m=6\lceil L^2/6\rceil\) fresh bits. These tests fit
since \(L^2=o(n/r^2)\).

Use states \(0,1,2\) and a failure sink. Start at \(0\). A failed
literal leads to the sink. On the last counter bit send the updated
residue to \(0\) on success and to the sink otherwise. All unused
layers act as identities. The only positive-probability boundary path
from \(0\) to \(0\) stays at \(0\) at every child boundary. The common
probability of its active transitions is
\[
 p=2^{-\lceil2H_0\rceil}(1+2^{1-m})/3
    <2^{-H_0}<2^{-H_0/(4r)} .
\]
Thus all \(j\) are rare in the sense of Theorem D. We check its three
alternatives in turn.

\begin{enumerate}
\item For a nonempty Walsh support of size \(k\), the roots-of-unity
filter with \(\omega=e^{2\pi i/3}\) gives the residue indicator
coefficient
\[
 \frac{2\operatorname{Re}((1+\omega)^{m-k}(1-\omega)^k)}{3\cdot2^m}.
\]
Since \(6\mid m\), odd levels vanish and even levels have magnitude
\(2\cdot3^{k/2}/(3\cdot2^m)\). The constant is
\((1+2^{1-m})/3\), which gives the probability above. The Walsh norm is
\[
 \frac13+\frac{(1+\sqrt3)^m+(1-\sqrt3)^m}{3\cdot2^m}.
\]
This eventually exceeds \(n^A\). Disjoint products multiply norms,
and the literal factors have norm one. Removing at most \(t\) rare
indices still leaves at least one such factor of large norm.
\item The whole path has mass
\(p^j=2^{-\Theta(H_0\sqrt r)}=n^{-o(1)}>n^{-10}\) eventually.
For any set \(I\) of at most \(t\) children with path probabilities
\(p_i\), the adjusted product \(\prod_{i\in I}\max\{p_i,1/n\}\)
is at least the whole path mass.
\item A positive-probability path with the same two parent endpoints
must coincide with this path. All \(j\) active transitions have
probability below \(2^{-H_0/(4r)}\), so retaining at most \(t-1\)
of them and replacing the rest by transitions at or above the
threshold is impossible.
\end{enumerate}
Theorem~\ref{thm:main} permits these tables without a path condition.

\section{The entropy cost of fair subcubes}\label{sec:10}

The residue counter above already illustrates a cost of high precision.
One can expose part of the tape, average the product of three-cycles
over the remaining nearly fair bits and take absolute values. How
much entropy must a single generator supply for this argument to
work on every support?

In this section and the next, \(X\) denotes the \emph{whole} output of
an arbitrary generator. The only assumption on its implementation is
that it uses \(s\) uniform seed bits. In particular \(H(X)\le s\) even
for nonlinear generators with arbitrary sharing of randomness.

For a finite law \(p\), write \(H(p)=-\sum_{p(x)>0}p(x)\log_2 p(x)\) and use \(H_2(t)\) for
the entropy of \((t,1-t)\). Total variation is half the sum of absolute differences of the
point masses. All entropies and logarithms are binary.

Fix a set \(F\) of \(m\) coordinates. We impose a condition on the
marginal \(X_F\), independent of its implementation.

An exposure \(C\) specifies \(T(C)\subseteq F\) and the values of all coordinates of
\(F\setminus T(C)\). It may include extra information and independent randomness. Let \(K=|T(C)|\) and let \(d(C)\) be the total variation distance of the
conditional law on \(T(C)\) from uniform. One may always charge a bad exposure by revealing
everything there, setting \(K=0\) and \(d=0\). A sufficient certificate for a small modulus of
the counter is
\begin{equation}\label{eq:24}
\E[2^{-K}+2d(C)]\le 2^{-t}.
\end{equation}
Indeed, for \(\omega=\exp(2\pi i/3)\), averaging \(\omega^{\sum_{i\in F} X_i}\) on a uniform
subcube of dimension \(K\) gives modulus exactly \(2^{-K}\), since \(|1+\omega|=1\).

The complex mean changes by at most twice total variation. If
\(Z_F=\sum_{i\in F}X_i\), then for each residue \(a\),
\[
 \Pr[Z_F\equiv a\bmod 3]
  =\tfrac13+\tfrac23\operatorname{Re}\bigl(\omega^{-a}\E\omega^{Z_F}\bigr).
\]
Each residue is tested by a width-three permutation program.
The fair complex mean has modulus \(2^{-m}\). Thus~\eqn{24} gives
error at most \((2/3)(2^{-t}+2^{-m})\), which is \(O(2^{-b})\)
for \(m\ge b\) and \(t=b-O(1)\).
Cancellation between different exposures is outside the hypothesis.

\begin{theorem}[Cost of absolute counter estimates]\label{thm:counter}
Let \(t\ge8\), \(n\ge2t\) and \(m_0\ge t\) be integers.
Fix one output law. For every integer \(j\ge1\) with \(m_0 2^j\le n\)
and every \(F\subseteq[n]\) of size \(m_0 2^j\), suppose there exists
an exposure satisfying~\eqn{24}. The exposure can depend on \(F\).
Then
\begin{equation}\label{eq:25}
s\ \ge\ (t/16)\lfloor\log(n/m_0)\rfloor .
\end{equation}
\end{theorem}

\begin{proof}
The same weighted count of cube edges will be useful here and in
the tree argument. For a random binary string \(Y\) of law \(p\), put
\[
 \mathcal E(Y)=\sum_i\sum_z\min\{p(z),p(z\oplus e_i)\}.
\]
Here \(e_i\) flips bit \(i\). Group the two orientations of each edge.
If its endpoint masses are \(a,b\) with \(a+b>0\), then
\(2\min(a,b)\le(a+b)H_2(a/(a+b))\) by concavity of binary
entropy on each side of \(1/2\). Thus
\[
 \mathcal E(Y)\le\sum_i H(Y_i\mid Y_{-i})\le H(Y).
\]
The last inequality follows from the chain rule since conditioning
on all other bits can only decrease each summand.

Fix a listed \(F\). At each exposure, write \(P\) for the conditional
law of \(X_F\) and \(J_i\) for a flip of a free bit. The uniform law
on the exposed cube is invariant under \(J_i\). Hence
\(\|P-(J_i)_*P\|_{\TV}\le 2d(C)\), and the contribution of this
bit to the edge count is at least \(a_C=(1-2d(C))_+\).
The edge count is concave in the law, being a sum of minima.
Consequently \(\mathcal E(X_F)\ge\E[a_C K]\). Convexity twice gives
\[
 2^{-\E[a_C K]}\le\E 2^{-a_C K}
 \le\E[1-a_C+a_C2^{-K}]\le 2^{-t}
\]
by~\eqn{24}. Thus every listed projection has edge count at least
\(t\). Extra exposure information can also be averaged out at fixed
free set and fixed values, by convexity of total variation.

For any half \(A\) of \(F\), the chain rule gives
\[
 H(X_F)-H(X_A)\ge
 \sum_{i\in F\setminus A} H(X_i\mid X_{F\setminus\{i\}}).
\]
Averaging over uniform halves gives a drop of at least \(t/2\).
Write \(J_0=\lfloor\log(n/m_0)\rfloor\). When \(J_0<1\),
\eqn{25} follows from \(s\ge0\). For \(J_0\ge1\), start at size
\(m_0 2^{J_0}\) and take \(J_0-1\) successive uniform halves.
The last projection, of size \(2m_0\), itself has entropy at least
\(t\). Including it even when there are no halvings gives
\[
               s\ge H(X)\ge (J_0+1)t/2 .
\]
For a nonempty list this stronger estimate holds for every positive \(t\).
\end{proof}

\paragraph{Consequences for sparse rows.} For \(1\ll b\le n/4\),
to use~\eqn{24} at precision \(t=b-O(1)\) for every support of size at
least \(b\), take \(m_0=b\) (decreasing \(t\) to at most \(b\) if needed).
This gives \(\Omega(b\log(n/b))\) bits. At \(b=\Theta(L)\) it gives
\(\Omega(L^2)\).

For a word of optional three-cycles on \(F\), all units are singletons.
In~\eqn{8} take \(H=C=1\). Expose the selected mask and all rows
except its independent additive row. This fixes the baseline and
every unmarked bit. Given a successful mask the toggles have the
projected row law. Uniformity over baseline-dependent bounded tests
bounds the average conditional total variation by taking the sign of
the difference of the two conditional masses. On failure expose the
entire tape. Taking absolute values at the cycle step then incurs the
two costs in~\eqn{24}, or larger upper bounds for them. Using the signed
contraction bound \(7/8\) would only increase the charge.

For short words \sect{4.3} uses a direct expansion. At \(t=\Theta(L)\)
one may omit sizes up to a polylogarithmic \(m_0\ge t\), or even
\(m_0=\lceil n^{1-\delta}\rceil\) for fixed \(0<\delta<1\), without
losing the quadratic conclusion. If only a scalar Fourier
comparison is proved and it does not supply the joint or conditional assertion,~\eqn{25} need
not apply.

\subsection{Attaining the bound at logarithmic precision}\label{sec:10.1}
For positive integers \(t=\Theta(L)\), one law satisfies~\eqn{24}
simultaneously for every \(F\) of size at least \(t\) using \(O(L^2)\)
bits. Put \(C_0=2^{16}\).

Set \(k=8t\). Draw \(k\)-wise independent uniform
\(L\)-bit priorities at the \(n\) coordinates by evaluating a
polynomial of degree less than \(k\) with independent uniform
coefficients at distinct points of a binary field of dimension the least power of two at least
\(L\), and projecting to \(L\) bits. Interpolation proves independence.

For each rate \(2^{-j}\), \(0\le j\le L\), mark the positions whose priorities begin with
\(j\) zeros. XOR independent small-bias rows on these masks with bias \(2^{-10 C_0 t}\). Add
by XOR an independent \(t\)-wise uniform binary row, using another polynomial of degree below
\(t\) and retaining one bit per coordinate. This also works with any additional independent
offset. The two polynomials cost \(O(tL)\) bits and the small-bias fields cost
\(O((L+1)(L+t))\) in total.

For \(m=t\), expose all randomness except that last polynomial. Then \(K=t\) and \(d=0\) exactly.

For \(m>t\) include the last polynomial in the exposure. If
\(t<m<C_0t\), take the all-marked row. Then \(K=m\) deterministically.

In the remaining case \(m\ge C_0t\), choose a rate with mean count
\(\mu\in[C_0t,2C_0t)\) on \(F\). The \(k\)-th centered moment of
its count \(V\) agrees with that of a sum of independent Bernoulli
trials. For the independent sum the centered exponential moment is
at most \(\exp(\mu u^2)\) for \(|u|\le1\), by \(e^u-1-u\le u^2\).
Using \(|x|^k\le k!(e^{ux}+e^{-ux})/u^k\) with
\(u=\sqrt{k/\mu}\le1\) and transferring just the \(k\)-th moment gives
\[
\Pr[|V-\mu|\ge\mu/2]\le 2(2e\sqrt{k/\mu})^k<2^{-2t-3}.
\]
In either case with \(m>t\), outside the stated failure event there are \(t+1\le K\le4C_0t\)
toggles. Given the priorities and all other rows, their total variation from uniform is at
most \(2^{4C_0t}2^{-10C_0t}\) by expanding indicators into characters.

Expose the entire tape on failure. The cost in~\eqn{24} is at most
\(2^{-(t+1)}+2^{-2t-3}+2^{1-6C_0t}\le 2^{-t}\). \sect{2} gives the field and small-bias
constructions. One can include the ordinary tree of \sect{2.2} with \(b=\Theta(L)\) as an
independent XOR offset to obtain the usual \(O(L^2)\) two-sided guarantee at the same time, by
fixing the other rows and swapping input labels.

\section{Changing a child bit while preserving sibling parities}\label{sec:11}

Suppose we ask to change only one bit in a given interval. At one
node a fair bit in each child does the job. The cost changes if the
same output law must permit such a change at every scale, even when
the other children need preserve just one prescribed parity each.

Fix an integer \(q\ge 2\), write \(D_0=\lfloor\log_q n\rfloor\), and partition the first
\(q^{D_0}\) coordinates by a complete ordered \(q\)-ary interval tree down to singletons. Use
one output \(X\) from an \(s\)-bit uniform seed throughout. At each internal node \(N\) write
\(V=(V_1,\ldots,V_q)\) for its restriction in child order, with law \(\mu=\mu_N\). A
subcoupling is a nonnegative measure on pairs \((v,v')\) with both marginals bounded pointwise
by \(\mu\). Its mass need not be one.

At a given node choose a child \(i\) and a tuple \(R_{-i}=(R_j)_{j\ne i}\)
of nonzero binary linear forms, one on each sibling. We seek a
subcoupling \(\pi_{N,i,R_{-i}}\) supported on
\begin{equation}\label{eq:26}
\operatorname{dist}_{\rm Ham}(v_i,v'_i)=1,\qquad
  R_jv_j=R_jv'_j\quad(j\ne i).
\end{equation}

The changed coordinate can vary with the pair. The sibling strings can change subject to the
displayed equalities.
The subcoupling can depend on the node, the child and the whole tuple of forms. We impose no condition on the distribution
of the record under \(X\).

\begin{theorem}[Entropy loss along a tree]\label{thm:sibling}
Fix one law of the \(n\)-bit output of an \(s\)-bit uniform seed.
Suppose that at every internal node \(N\), for every child \(i\) and
every tuple of nonzero binary linear forms \((R_j)_{j\ne i}\) on the
respective siblings, there exists a subcoupling of mass at least
\(1/2\) satisfying~\eqn{26}, with both marginals dominated by \(\mu_N\).
If \(q\ge256\log(2s+2)\), then
\begin{equation}\label{eq:27}
s\ge qD_0/100.
\end{equation}
For \(L\le q\le L^2\) the conclusion holds for all sufficiently large
\(n\) without the condition on \(s\).
\end{theorem}

Indeed if the condition on \(s\) fails, then
\(s>2^{q/256-1}-1\), whereas \(qD_0\le L^3\) in the indicated range.
The same comparison works for fixed constant multiples of its endpoints.
In particular \(q=L\) costs \(\Omega(L^2/\log L)\) bits, and \(q=hL\)
costs \(\Omega(hL^2/\log L)\) for integers \(1\le h\le L\).

Two examples explain the quantifiers. For one designated child, put a fair bit at one position
in it and zeros everywhere else. Flipping that bit preserves the law and every sibling string,
giving mass one. One independent fair bit per child similarly handles every choice at a single
node for \(q\) seed bits. At depth at least two, using just these \(q\) bits at the root
leaves a fixed grandchild where no change is possible.

Even at a single node one must allow the pairing to depend on the forms. For two children of
length two, take a uniform second child \(Z\), and first child \((\ind_{\{Z=00\}},0)\). For
each nonzero form on \(Z\), exchange the two atoms in its zero fiber. This gives mass \(1/2\)
and changes one bit of the first child. Preserving all forms with the same pairing would fix
\(Z\) and hence the first child.

\subsection{The entropy drop at one node}\label{sec:11.1}

A pair that changes many children must pass many independent parity
checks. The pairing itself can depend on those checks. We account for
this dependence by weighting each possible pair by the conditional
probability of extending its child strings to its two endpoints.

\begin{proof}[Proof of Theorem~\ref{thm:sibling}]
Work at a single internal node. Put \(d_i=H(V\mid V_i)\),
\(p_i(z)=\Pr[V_i=z]\) and let \(z'\sim z\) denote distance one.
The edge estimate from the proof of Theorem~\ref{thm:counter} gives
\begin{equation}\label{eq:28}
 \sum_z\sum_{z'\sim z}\min(p_i(z),p_i(z'))
      =\mathcal E(V_i)\le H(V_i)\le s .
\end{equation}
Draw independent uniform nonzero forms \(R_j\) and set \(B_j=R_jV_j\).
For each \(i\), choose \(\pi_i\) using only \(R_{-i}\) and scale its
mass down to \(1/2\). Holding back \(R_i\) lets us test the change
in child \(i\) with an independent form. Write
\(\langle f\rangle_i=\E_R\int f\,d\pi_i\).
We first bound the average number \(k(v,w)\) of children on which
the endpoints differ.

\paragraph{The cost of changing siblings.}
For a positive-mass endpoint put
\(r_i(v)=\mu(v)/p_i(v_i)\). Fix two such endpoints with
\(z=v_i\sim w_i=z'\). A nonzero difference passes a uniform nonzero
parity check with probability at most \(1/2\), by counting the forms
in its annihilator. Hence all sibling checks pass with probability
at most \(2^{1-k(v,w)}\). For every realization of the forms,
\(\pi_i(v,w)\le\min(\mu(v),\mu(w))\), and this mass is zero if
any check fails. Bounding the first minimum by either endpoint mass
and the second by the opposite conditional probability gives
\[
 \min(\mu(v),\mu(w))\min(r_i(v),r_i(w))
 \le \min(p_i(z),p_i(z'))r_i(v)r_i(w),
\]
where we use the smaller of the two resulting bounds. On each side
the conditional probabilities sum to one over all extensions of the
child string. Summing at each oriented edge and using~\eqn{28} yields
\[
 \big\langle 2^{k-1}\min(r_i(v),r_i(w))\big\rangle_i\le s .
\]
This estimate allows a different pairing for every tuple of forms.

Apply Jensen's inequality for \(\log\) to the probability average
\(2\langle\cdot\rangle_i\), using \(s+1\) as an upper bound in the
last display. Each marginal is dominated by \(\mu\), so the integral
of \(-\log r_i\) at either endpoint is at most \(d_i\). Therefore
\[
 \langle k\rangle_i
 \le \tfrac12(1+\log(2s+2))
     +\big\langle-\log\min(r_i(v),r_i(w))\big\rangle_i
 \le \tfrac12(1+\log(2s+2))+2d_i .
\]

\paragraph{Counting unchanged children.}
Call a pair detected if its \(i\)-th answers differ. Conditional on
\(R_{-i}\) and the pair, the unused form \(R_i\) detects its one-bit
change with probability at least \(1/2\). Thus the expected mass of
detected pairs, counted once per unchanged child, is at least
\(\tfrac12\langle q-k\rangle_i\).

For fixed forms and a fixed child \(j\), the mass of detected pairs
agreeing at \(j\) is at most \(H(B_i\mid B_{-i},V_j)\). Indeed,
in each fiber of \((B_{-i},V_j)\) the two directions together cost
at most twice the smaller mass of the two answers, as in~\eqn{28}.
Averaging over the forms and using the chain rule gives
\[
 \sum_i H(B_i\mid B_{-i},V_j,R)\le H(B\mid V_j,R)
 \le H(V\mid V_j,R)=d_j .
\]
Here \(B\) is determined by \((V,R)\), and \(R\) is independent of \(V\).
Summing over \(j\) gives
\[
 \sum_j d_j\ge\tfrac12\sum_i\langle q-k\rangle_i
 \ge \frac q4(q-1-\log(2s+2))-\sum_i d_i .
\]
Since \(d_i=H(V)-H(V_i)\), the mean drop on passing to a uniform
child is at least \((q-1-\log(2s+2))/8\). The drops telescope down
a uniform path, giving, for every \(q\ge2\),
\[
 s\ge \frac{D_0}{8}\big(q-1-\log(2s+2)\big).
\]
This implies~\eqn{27} under the stated hypothesis. In fact
\(q\ge2(1+\log(2s+2))\) already gives \(s\ge qD_0/16\).
\end{proof}

\subsection{Scalar events and exposed data}\label{sec:11.2}

Each prescribed sibling record is a two-live event of fair
probability \(2^{-(q-1)}\). Keep a parity register, check the
specified answer at the last bit of each sibling, reset on
success, and enter the absorbing failure state otherwise.
Ignore child \(i\).

The scalar conjunction of a prescribed sibling record and a prescribed child counter residue
has width at most four. Reuse live labels \(0,1\) for sibling parity and \(0,1,2\) for the
child's Hamming weight modulo three, with a common absorbing failure state. On the last bit of
each interval, update, check the required answer and reset to \(0\) on success. This works
also for a singleton. The comparison we shall use allows a bounded test to depend on an
exposed baseline. Such tests need not be functions of the final tape.

For example, take a uniform baseline \(Y\) and two marked positions, one in the child and one
in a sibling. Use that sibling coordinate as its form. Independently of \(Y\), draw a fair
sibling toggle \(R\) and a child toggle \(U\) equal to \(R\) with probability \(3/4\) and to
\(1-R\) otherwise. Replacing \(U\) by an independent fair bit leaves the entire final tape
uniform in both experiments. In the exposed data the record and \(Y\)
recover \(R\), so the test \(U=R\) has means \(3/4\) and \(1/2\).
Even zero error on the final tape leaves this difference.

\subsection{Obtaining a subcoupling by joint replacement}\label{sec:11.3}

To pair outputs we first compare the child toggles jointly with the
sibling answers in a common experiment. Fix \(N,i,R_{-i}\) and
write \(B_{-i}=(R_jV_j)_{j\ne i}\)
for the actual sibling answers. Use \emph{one
finite experiment for all} \(2^{q-1}\) patterns of \(B_{-i}\). On success, of probability \(m\), the
exposed data \(Y\) include the mask, a nonempty marked set \(\mathcal T\) in child \(i\) and its
baseline string. The actual child is the baseline with the bits in \(\mathcal T\) toggled by a string
\(u\). The ideal experiment keeps \(Y\) and the actual sibling record, and draws independent
fair toggles on \(\mathcal T\). Write \(P,Q\) for the actual and ideal laws of the exposed data, record
and toggles restricted to success, \emph{without renormalizing}. Both have mass \(m\). Suppose
that for each pattern \(a\) and every family of real functions \(|f_Y|\le1\),
\begin{equation}\label{eq:29}
\left|\int \ind_{\{B_{-i}=a\}} f_Y(u)\,d(P-Q)(Y,B_{-i},u)\right|
       \le \eta\,2^{-(q-1)}+\zeta .
\end{equation}
Here \(\zeta\) is an additive probability allowance. The parameter \(\tau=64h\) in \sect{1.2}
is an exponent. For any event in this joint space, take its section at each \(a\) as the test
in~\eqn{29}. Summation gives
\[
\|P-Q\|_{\TV}\le \xi=\eta+2^{q-1}\zeta.
\]
This avoids dividing by a possibly tiny record probability.

Let \(J\) flip the first marked toggle, fixing all other data. It is an involution with
\(J_*Q=Q\), so \(\|P-J_*P\|_{\TV}\le2\xi\). Pair each atom \(z\) with \(Jz\) at mass
\(\min\{P(z),P(Jz)\}\).

Because \(J\) is an involution, both marginals are dominated by \(P\).
Their common mass is
\[
  \sum_z\min\{P(z),P(Jz)\}
   =m-\tfrac12\sum_z|P(z)-P(Jz)|\ge m-2\xi .
\]

Lift each endpoint according to its actual conditional tape law on success given that
endpoint, omitting zero masses. The lifted marginals are dominated by the actual successful
tape measure and hence by the unconditional tape law. Both endpoints have the same child
baseline, mask and sibling answers, and their child strings differ in one bit. Projecting to
\(N\) gives the required support with mass at least \(m-2\xi\).

For the sampler in~\eqn{1} take \(T\) as in \sect{1.2}. Put an optional
three-cycle at each position of the chosen child, so all its units
are singletons. Take \(q=hL\) on the main branch. At child length at
least \(L\) use the first crossing in \sect{4.2}, which depends on the
child length alone. With probability at least \(1-2^{-2z_0}\) it
marks between \(T/64\) and \(4BT\le L\) child bits. At smaller lengths
take the all-marked row, with success certain. The choice of row
only specifies which parts of the same sampler to expose.

Fix a successful mask. In~\eqn{8} take \(H\) to test the sibling
record, \(C=1\), and the marked child bits as the singleton forms.
The offset includes \(Z\) and every other masked row. This offset,
the base row and the chosen additive row are mutually independent.
The exposed data are the mask and the baseline, common to every
pattern. For each pattern the estimate averages over the baseline
and the chosen row and is uniform over functions of the baseline.
Summing over successful masks with their original probabilities gives
\eqn{29} with \(\eta=0\) and \(\zeta=2^L(\delta_m+2\sqrt\Delta)\). Hence
\[
\begin{aligned}
 2^{q-1}\zeta&=2^{q-1+L}(\delta_m+2\sqrt{\Delta})\\
 &=2^{-(P_0-h-1)L-1}+2^{-(D/2-h-1)L}=o(1).
\end{aligned}
\]

In particular \(m-2\xi\ge1/2\) for large \(n\), so~\eqn{26} holds at every
node for every prescribed query. Only the choice of row and the
subcoupling vary with the query. Theorem~\ref{thm:sibling} therefore
gives \(\Omega(hL^2/\log L)\) bits for this law on the main branch,
matching the order in Theorem~\ref{thm:main}.

At fixed error one can instead give the mask and sparse row the
common bias target \(\Delta\) and use the shorter cutoff \(T\).
For \(m\ge T\) singleton units, \(W(p)=mp\), so the first crossing
has mean in \([T,BT]\). The centered moment bound for the count
and the transfer for subcubes in \sect{4.2} apply directly. There
are no collisions or literals, so the bound \(p\le BT/L\) is
unnecessary. At \(p=1\) the count is deterministic. Below \(T\)
mark everything. In~\eqn{8} we now have \(\E_U t^2\le\Delta^2\)
and \(\E|t(Y)|\le\sqrt{\E t(Y)^2}\). The cost per pattern is at most
\(2^{4BT+1}\sqrt{\Delta^2+\Delta}\).
Since \(4BT=O(L^{3/8})\), summing over \(2^{L-1}\) patterns still
costs \(o(1)\) at \(q=L\).

\subsection{A matching construction for the tree property}\label{sec:11.4}

For \(L\le q\le L^2\), use the local spacing factor
\(B=2^{\lfloor\log q\rfloor}\) and start at \(2^{-L}\). Multiply
the rate by \(B\) up to a cap of one, taking all resulting levels. At each level use a fresh
mask of pairwise independent marks at that density, using two random field coefficients for an
affine polynomial as in \sect{10.1}. Add an independent \(2^{-1024q}\)-biased row on this mask
by XOR. Each level costs \(O(q+L)\) bits. Total seed length is \(O(q(1+L/\log q))=O(qD_0)\) in
this range for large \(n\).

For a child of length \(m\ge32\) take the first level of mean at least \(32\) on that child.
The mean is at most \(32q\). The chance of zero is at most \(1/32\) by the variance bound and
that of more than \(256q\) is at most \(1/8\) by Markov. For \(m<32\) take the last level.

On a good mask fix all other rows. The marked child bits and the nonzero restrictions of the
sibling forms to the mask are independent linear forms in the algebraic sense, since their
supports are disjoint. On at most \(257q\) such forms every nonconstant character has bias at
most \(2^{-1024q}\). Their joint law differs from uniform by at most \(2^{257q-1024q}\) in
total variation by Fourier expansion. The forms with zero restriction are fixed.

Replacing just the marked child bits by independent fair bits while keeping the actual record
costs at most twice this distance, by the triangle inequality through the fully uniform law
and contraction under projection. This comparison holds for each good fixed mask and offset.
Its error in any one bounded test of a specified pattern and the marked bits is at most
\(4\cdot2^{-767q}\).

The successful mass is at least \(1-1/32-1/8\). Even after summing the bounded-test error over
all records, the flip argument gives mass at least \(1/2\), proving~\eqn{26}. This
construction can also be added independently by XOR to any PRG for the class since a fixed
translation just swaps the two letters at chosen layers.

\section{Precision limits of the resampling argument}\label{sec:12}

The two entropy theorems have different hypotheses. The first already
charges quadratic seed at inverse-polynomial error if absolute counter
estimates are used on all large supports. The second charges the
precision of a joint comparison on a tree. We now relate that precision
to the number of excursions, and specify the additional assumption
needed for this relation.

\subsection{The size of an absolute remainder}\label{sec:12.1}

The switch example from \sect{1.1} shows that the depth dictated by the factorial in~\eqn{23}
has the correct order for a uniform bound on the absolute remainder.
Here \(h\) is any positive integer depth.

For any sufficiently large \(n\), take the largest integer \(m\) with
\(2^m(m+12)\le n\). Use \(N=2^m\) blocks of length \(m+12\) followed
by identity layers. Since \(n<2N(m+13)\), we have \(m=\Theta(\log n)\)
and \(N=\Theta(n/\log n)\). Thus \(h\le L\) implies \(h\le N/2\)
for large \(n\). Give each side a home
and a tracking state. A block begins by going to the tracking state of the current side on one
and its home on zero. In the interior, one preserves the current state and zero returns it
home. At the last step one sends a tracker to the opposite home and preserves a home, while
zero sends either state to its own home. Each block switches on all ones, with probability
\(u=2^{-12}/N\).

The two home rows are separated by \((1-2u)^N\ge1-2^{-11}\). At block boundaries each process
favors its original side. Inside a block it favors the corresponding home, with ties after the
first bit resolved toward the home. The two homes are therefore the distinguished states.

There is one possible opposite excursion from each side per block, from its initial boundary
to its end. In the rerouted computation from a home, every preceding block ends at that same
home. Thus for any \(h\) strictly increasing blocks the reach indicators equal one, and the
specified flags occur with probability \(u^h\). For the terminal answer accepting one of the
two homes, the actual suffix answers on the two starts are complementary on every tape. Of the
\(2^h\) signed continuations exactly \(2^{h-1}\) accept. The expectation of the sum of the
absolute remainder terms in this expansion is
\[
2^{h-1}\binom Nh u^h
                 \ge \frac{2^{-12h-1}}{h!}\qquad (h\le N/2).
\]
Consequently this absolute sum cannot in general be made \(\le 2^{-b}\) with
\(h=o(b/\log(2+b))\) as \(b\) grows and \(N\) is taken sufficiently large. Indeed
\(\log(h!)\le h\log h\), so the negative logarithm of the displayed lower bound would be
\(o(b)\). This concerns the indicated expansion. It does not exclude cancellation, a different
truncation rule, or a direct estimate on the actual suffix.

\paragraph{What exact block marginals can certify.}
For this example we can compute exactly how much the acceptance
probability can vary if we know the full law on every \(k\) blocks.
Here \(1\le k\le N/2\), and each such law is uniform. We allow
arbitrary laws on the whole tape. Write \(J\) for the number of
switches. Starting at one home and accepting the other tests the
parity of \(J\). The diameter of the set of acceptance probabilities is
\[
  2^{k-1}\binom Nk u^k(1-\rho_N),\qquad
  \rho_j=k\int_0^1(1-z)^{k-1}(1-2z)^{j-k}\,dz\quad(j\ge k).
\]
In particular it is within a factor four of the absolute remainder
above at depth \(k\).

\emph{The range of the parity test.}
The marginal condition fixes \(\E\binom Ji=\binom Ni u^i\) for
\(0\le i\le k\), by summing over sets of switches. Taylor expansion
of \((1-2z)^j\) at zero, with integral remainder at one, gives
\[
 (-1)^j=\sum_{i<k}(-2)^i\binom ji
               +(-2)^k\binom jk\rho_j ,
\]
where the last term is zero for \(j<k\).
For \(k\le j\le N\) we have \(\rho_N\le\rho_j\le\rho_k=1\).
When \(k=1\) the integral is zero for even \(j\) and \(1/j\) for
odd \(j\), and \(N\) is even. For \(k\ge2\), consider
\(\rho_j-\rho_{j+1}\). Its integrand contains the extra factor
\(2z\). If \(j-k\) is odd, pair \(z\) with \(1-z\) for
\(0\le z\le1/2\) and use
\(z(1-z)^{k-1}\ge(1-z)z^{k-1}\). For even \(j-k\) the integrand is
nonnegative throughout. Also \(\rho_N\ge0\) by the same pairing
without the extra factor. For \(k\ge2\), splitting at \(1/2\) and
using \(1-2z\le e^{-2z}\) on the first half gives
\(\rho_N\le k/(2(N-k))+2^{-k}\le3/4\).
Put \(\bar\rho=\E[\binom Jk\rho_J]/(\binom Nk u^k)\), with zero
contribution for \(J<k\). This is a weighted average in \([\rho_N,1]\).
Taking expectations gives
\[
 \Pr[J\text{ odd}]
 =\tfrac12\left(1-\sum_{i<k}(-2)^i\binom Ni u^i\right)
   +(-1)^{k+1}2^{k-1}\binom Nk u^k\,\bar\rho .
\]
The endpoints therefore differ by at most the claimed diameter.

\emph{Attaining both endpoints.}
We need two laws on the set of switches, one supported on counts
\(0,\ldots,k\), the other on \(0,\ldots,k-1,N\). These put all
the weight in the remainder at \(k\) and \(N\), respectively.
For \(0\le d\le a\le N\) let the probability of each particular
set of size \(j\le d\) among \(a\) positions be
\[
 w_{a,d}(j)=u^j\sum_{i=0}^{d-j}(-u)^i\binom{a-j}{i},
\]
and put zero mass on larger sets. The terms decrease in modulus
since \(Nu<1\), so these masses are nonnegative. Inclusion--exclusion
gives probability \(u^j\) of containing any specified \(j\)-set for
\(j\le d\), including normalization at zero. Indeed this is the
inversion of those containment probabilities with zero values above
\(d\). Use \(w_{N,k}\) for the first law.

For the second law put mass \(u^k\) on the full set and give each
particular set of size \(j<k\) mass \((1-u)w_{N-1,k-1}(j)\).
All other masses vanish. For \(k=1\) we simply choose the full set
with probability \(u\) and the empty set otherwise. For \(k\ge2\)
this is the all-ones extremizer of Berend et al.~\cite[Theorem~2.2,
formula~(10)]{bekk}, since \(u=2^{-12}/N\le1/(N-k+1)\).

To check the law directly, restrict to sets missing one specified
position. The resulting \emph{unnormalized} measure on the other
positions is \((1-u)w_{N-1,k-1}\). A prescribed \(k\)-set is
contained only in the full atom, of mass \(u^k\). For \(j<k\),
split according to the presence of one further position. Descending
induction gives containment probability \(u^{j+1}+(1-u)u^j=u^j\),
including total mass one at \(j=0\).

For either law, inclusion--exclusion gives independent Bernoulli
switches on any \(k\) positions. Fill each block independently
conditional on its switch, using the fair conditional law. This
recovers the uniform law on each set of \(k\) full blocks. Give any
padding independent fair bits. The two laws attain the endpoints
\(\bar\rho=1\) and \(\bar\rho=\rho_N\), and mixtures fill the interval.

Benjamini, Gurel-Gurevich, and Peled~\cite[Section~4.2]{bggp} study
the OR of block events under limited independence of the individual
bits. Here the test is parity and the marginals specify whole blocks.
The parity of disjoint ANDs is itself a read-once polynomial over
\(\F_2\), for which Meka, Reingold, and Tal~\cite[full version, Theorem~3]{mrt}
give seed length \(\widetilde O(\log(n/\varepsilon))\).

\subsection{The consequence of requiring joint precision at each depth}\label{sec:12.2}

Theorem~\ref{thm:sibling} also applies if the sibling comparisons are only required on the top
half of the tree, with \(\lfloor D_0/2\rfloor\) in place of \(D_0\). The same telescoping
argument ends at a node whose entropy is nonnegative. The smallest child used there has length
\(q^{D_0-\lfloor D_0/2\rfloor}\ge\sqrt{n/q}\). Direct expansion on words of polylogarithmic
length does not avoid the bound.

Suppose that \emph{one law} supplies~\eqn{29} at every node in these levels, for every child
and every tuple of sibling forms, with \(m\ge3/4\), \(\eta\le1/32\) and \(\zeta\le 2^{-q-4}\).
Then \(2^{q-1}\zeta\le1/32\), so \(\xi\le1/16\) and
\(m-2\xi\ge5/8\). For \(q=\Theta(hL)\) with \(1\le h\le L\),
we have \(\lfloor D_0/2\rfloor=\Theta(L/\log L)\).
The argument removing the size condition in Theorem~\ref{thm:sibling}
still applies with fixed constant multiples of \(L\) and \(L^2\)
as endpoints. The cost on these levels alone is therefore
\(\Omega(hL^2/\log L)\) bits.

In this range \(1\le h\le L\), consider a method that bounds
the absolute flag tail in \sect{12.1} and requires one law to supply the joint
guarantee above at \(q=\Theta(hL)\). With \(h=\Theta(1+b/\log(2+b))\) the lower
bound matches the order in Theorem~\ref{thm:main} throughout its
subquadratic regime. Such a method needs \(h=o(\log L)\), hence
\(b=o((\log L)\log\log L)\), to achieve \(s=o(L^2)\). At
\(b=\Theta(L)\) the joint guarantee with \(q\asymp L^2/\log L\)
alone would cost \(\Omega(L^3/(\log L)^2)\) bits. The ordinary
quadratic fallback makes no such comparison.

The connection between the number of flags and the requested joint precision is an explicit
hypothesis here. An argument that groups many excursion events before making a comparison need
not have this property.

\subsection{An explicit separation from scalar fooling}\label{sec:12.3}

Even with the seed bounds of Theorem~\ref{thm:main}, scalar fooling
need not provide either resampling property. For \(1\le b=O(L)\)
and sufficiently large \(n\), we construct a second explicit
generator of error at most \(2^{-b}\). Simultaneously for all
\(2\le q\le L^2\), its projection onto the first child of the root
has no two support points at distance one. This includes \(q=hL\)
on the main branch. The same holds for any projection containing that
child. The generator also violates the counter hypothesis for every
nonempty list of sizes prescribed by Theorem~\ref{thm:counter}.

The idea is to output the entire seed first. Two check bits will
detect every single-bit change in this prefix. The check bits and
the seed used for the remaining output must nevertheless look fresh
to a program that has just read the prefix. We exploit the fact that
at a cut the program can retain only four possible states.
We use the Hadamard matrix argument for inner-product discrepancy
of Chor and Goldreich~\cite{cg}. The visible seed also occurs in a
different model. For each fixed linear read budget, Mingus~\cite[Theorem~1]{mingus}
appends linearly many bits against adaptive readers with a suitable
linear bound on memory. Here the read order is fixed and the two
check bits enforce a distance condition.

Let \(s_0\) be the actual seed length of \(G_{n,b+1}\), including
any clipping. Let \(r_0\) be the least
power of two at least \(s_0+2b+10\). Use \(4r_0\) fair bits for four
consecutive strings \(a_1,a_2,a_3,a_4\), viewed as elements of the
field of dimension \(r_0\) from \sect{2.1}. Write \(x=(a_1,a_2,a_3,a_4)\),
\(u=a_1a_2\), \(v=a_3a_4\), and let \(P(a,a')\) denote the parity
of the concatenation. Form
\[
 \begin{gathered}
 \sigma=(u_1,\ldots,u_{s_0}),\\
 c_1=u_{s_0+1}\oplus P(a_3,a_4),\qquad
 c_2=v_1\oplus P(a_1,a_2).
 \end{gathered}
\]
Output \(x,c_1,c_2\), followed by the first \(n-4r_0-2\) bits of
\(G_{n,b+1}(\sigma)\). The first child has length
\(q^{D_0-1}>n/q^2\ge n/L^4\), so the initial \(4r_0+2=O(L^2)\)
bits fit. More generally the argument applies whenever
\(4r_0+2\le n/q^2\). At smaller lengths one can use
Theorem~\ref{thm:main} without the separation guarantee.

Different seeds differ in the prefix. If they differ there in
just one bit of \((a_1,a_2)\), then \(c_2\) changes, and a single
change in \((a_3,a_4)\) changes \(c_1\). This proves the distance
claim. Including \(x\) in the output is essential to this argument.

\paragraph{What the state reveals.}
Put \(T(x)=(c_1,c_2,\sigma)\). For a fixed program, let \(f_j(x)\)
indicate state \(j\) immediately after \(x\). For every nonconstant
binary character \(\chi\) of the \(s_0+2\) bits we have
\[
                 |\E_x f_j(x)\chi(T(x))|\le 2\cdot 2^{-r_0/2}.
\]
Indeed the character involves a nonzero linear functional \(\ell\)
of at least one field product. The coordinates of \(u\) used by
\(\sigma\) and \(c_1\) are distinct. Fix the other pair of factors.
On the selected pair \((a,a')\) the sign is
\((-1)^{\ell(aa')}\) times separate signs in \(a\) and \(a'\).
The matrix of this bilinear sign has orthogonal rows. For any
nonzero difference of row indices, multiplication by the difference
is a bijection, so the sum of the corresponding character is zero.

Cut between \(a\) and \(a'\). The state there partitions the
\(2^{r_0}\) choices of \(a\) into at most four sets.
On each set the indicator \(f_j\) depends only on \(a'\).
Put \(M=2^{r_0}\). For a set of density \(p\), the two signed
vectors have norms at most \(\sqrt{pM}\) and \(\sqrt M\). The sign
matrix has operator norm \(\sqrt M\). The normalized contribution
is at most \(M^{-2}\sqrt{pM}\sqrt M\sqrt M=2^{-r_0/2}\sqrt p\).
Summing the square roots costs at most two.

From state \(j\), acceptance on the rest of the tape is a Boolean
function \(g_j\) of the formal string \(T\). Its Walsh norm is at
most \(2^{(s_0+2)/2}\). Expanding each \(g_j\) and summing over
states shows that replacing \(T(x)\) by a fresh uniform string
changes acceptance by at most
\[
 4\cdot 2\cdot 2^{(s_0+2-r_0)/2}\le 2^{-b-1}.
\]
After this replacement fix \(x,c_1,c_2\). The remaining program
can ignore the unused generator outputs by identity steps, so
Theorem~\ref{thm:main} costs at most another \(2^{-b-1}\).

\paragraph{Resources and consequences.}
The new seed length is \(4r_0=O(s_0+b)\). Increasing \(b\) by one
increases \(h\) by at most one, since the threshold quadruples
and successive factorial weights grow by a factor of at least
eight. A crossing from \(h=g\) to \(h>g\) costs \(O(L^2)\), already
the order of the bound at \(h=g\). Thus the stated seed orders are
preserved. The two products, check bits and inner seed are computed
in polynomial time in \(L+b\) and \(O(r_0)\) work bits, as is any
requested output coordinate. For a single arity \(q=L\), the same
argument even allows \(b=o(n/L^3)\). Indeed
\(r_0=O(L(L+b))=o(n/L^2)\), and crossing \(h=g\) can occur only
at \(b=O(g\log(2g))\).

No pair on the first child can satisfy~\eqn{26}. If the list of
sizes prescribed by Theorem~\ref{thm:counter} is nonempty, its
largest member \(m_0 2^{\lfloor\log(n/m_0)\rfloor}\) exceeds \(n/2\).
The prefix of this length contains the visible seed and both checks,
so its support also has no neighbors. For every exposure outcome of
positive probability with \(K\ge1\), the complement of the free
coordinates in this prefix is fixed. Pairing along one free
coordinate shows that the conditional support occupies at most half
the cube. Hence \(d(C)\ge1/2\). For \(K=0\) we have \(2^{-K}=1\).
In either case the integrand in~\eqn{24} is at least one, ruling out
that estimate for positive \(t\). An empty list imposes no condition.

\paragraph{The nonuniform comparison.}
If a table is allowed, the same idea uses only \(O(L+b)\) seed
bits. For the inner generator take a power of two \(M\) between
\(100n\,2^{2(b+1)}\) and \(200n\,2^{2(b+1)}\) and sample \(M\)
independent uniform rows. For a centered Bernoulli variable
\(Y\), set \(\psi(t)=\ln\E e^{tY}\). Then \(\psi(0)=\psi'(0)=0\)
and \(\psi''(t)\) is a tilted variance, at most \(1/4\). Thus
\(\psi(t)\le t^2/8\). Exponential Markov at \(\pm4\delta\) bounds the
two-sided failure probability for empirical error \(\delta=2^{-b-1}\)
by \(2e^{-2M\delta^2}\). There are at most \(2^{16n+6}\) programs
after padding, from \(4^8\) letter pairs per layer, four starts
and sixteen terminal sets. A union bound supplies an inner table
with \(s_0=\log M\) bits. The preceding argument uses only its error
guarantee. The table itself need not have an efficient decoder.

\subsection{Related entropy estimates and the remaining question}\label{sec:12.4}

The observation on p.~10 of the note hosted by Hoza~\cite{narrow}
concerns \(r\) labels. Suppose every nonempty subset \(S\) has an \(i\in S\)
with \(H(X_i\mid X_{S\setminus\{i\}})\ge cL/|S|\). Deleting that label
and iterating gives joint entropy at least \(cL\sum_{j=1}^r1/j\) by the
chain rule. This argument conditions on all the other \emph{full labels}
in \(S\). In~\eqn{26} each sibling reveals one selected parity answer.
The weighted edge count and conditional extension probabilities
control pairs even when the coupling is chosen after the forms.

Peng and Wu~\cite[Part I, Theorems C and D]{pwthree} construct particular
small-bias assignments with a mask independent of the assignment.
Theorem C gives a modulo-three discrepancy after fair resampling,
quantified by the number of marked test positions. For each fixed
integer \(C\ge20\), Theorem D gives a width-four example along an
infinite sequence of lengths. Under its bounds on joint inclusion
probabilities in the mask, fair acceptance tends to one while the
probability that any filling succeeds tends to zero.

Part III, Section~8, equation~\textup{(10)} of that work charges fresh
bits when a round is certified to error \(2^{-E}\) uniformly over
remaining words followed by independent fair completion, with at
least \(2E\) labels available. Adding those charges across certified
rounds uses independent round seeds. Theorems~\ref{thm:counter}
and~\ref{thm:sibling} allow arbitrary sharing of seed bits.

It remains open here whether an explicit unweighted generator for
all ordered width-four programs can use \(o(L^2)\) seed bits at error
\(1/n\). Cancellation across masks, or an estimate of selected matrix
coefficients that avoids exposing a conditionally fair bit, could
evade the hypotheses above.

\appendix
\section{Estimates and implementation details}\label{sec:A}

\subsection{Independence used in the proof}\label{sec:A.1}

Different seed fields are independent. Bits from a single small-bias
field can be dependent. In \sect{3}, fair completion makes disjoint
blocks independent on each track. Across tracks we use H\"older.
In~\eqn{8}, conditional on the chosen mask, \(X,O,D_*\) are mutually
independent. For the second moment fix \(O\) and both independent
copies of \(D_*\), average over \(X\), then average over the fixed
draws. The resulting comparison averages over the baseline. In
\sect{4.3} the choice of pairs depends only on the mask and the words,
so fixing it and the current additive row leaves the base and denser
rows available for induction.

The Parseval calculation in \sect{6} and the cut argument use the
same law for \(Z\). Excursion probabilities multiply under fair input.
For generated input we compare an entire conjunction, or separate a
fixed cut. Estimate~\eqn{18} averages over \(S\). This suffices because
right-to-left replacement fixes the fair terminal column and sums
over only four possible starts.

\subsection{Precision of the restriction row}\label{sec:A.2}

In~\eqn{5}, \(\delta(1+C^2)\le2^{1-400u}\) and \(R\le L\). The square root term is at most
\(2^{7-16u}\). The long-interval separator failure uses \((3/4)^{16u}<2^{-6u}\), and the
short-interval estimate uses \(R b_0\ge128u\) and \(b_0\le128u\). For the fill,
\(5(3^8-1)\log_2(\exp(1))<48000\). Also \(\log(1+40u2^{2v_0})\le
2v_0+\lceil\log(100u)\rceil\). Hence the error in transferring the two bounded-degree
polynomials plus twice the fair majorant mean is below \(2^{-4u}\). The high-failure prefix
contributes at most \(\exp(-4u)+2^{-4u}\) when used. Adding~\eqn{5} and the bad histories
still gives less than \(2^{-DL}\).

\subsection{A two-way switch example}\label{sec:A.3}

Take home states \(0,1\) and tracking states \(2,3\), respectively. Consider a block of
\(k\ge11\) bits. Each tuple in the table gives the four images in state order \(0,1,2,3\).
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Position & On input \(0\) & On input \(1\)\\
\midrule
First & \((0,1,0,1)\) & \((2,3,2,3)\)\\
Interior & \((0,1,0,1)\) & \((0,1,2,3)\)\\
Last & \((0,1,0,1)\) & \((0,1,1,0)\)\\
\bottomrule
\end{tabular}
\end{center}
From either home the block switches sides exactly on \(1^k\). The two fair home rows have
distance \(1-2^{1-k}\). With the homes chosen at every boundary,~\eqn{20} counts two possible
switches, each of mass \(2^{-k}\). A different tie choice at the first interior boundary can
designate the tracking state on one side. Then that possible switch starts one step later and
its unweighted mass doubles. Its actual first-step reach has probability \(1/2\). This is why
the derivation of~\eqn{20} includes the reach probabilities.

\subsection{Computing a coordinate}\label{sec:A.4}
The decoder \texttt{generator.py} provides \texttt{seed\_length(n, b)}
and \texttt{output\_bit(n, b, seed, i)}. Reuse one uniform integer
in \([0,2^s)\) for all zero-based indices \(i\), with leaf exponent
\(i+1\). Read from low to high bits, taking restriction mask and
assignment pairs, final fill, mask and row pairs in increasing order,
then the tree. The all-marked mask costs no bits. The tree base and
the evaluation point of a field pair each come first in their fields.
The low half of a quadratic extension stores the coefficient of \(1\),
so the trace-one element in dimension \(t\) is encoded by \(2^{t-1}\).

Use the first round fixing \(i\), or the final fill. At rate \(j\),
add bit \(i\) of \(D_j\) if the \(l_j\)-bit mask block starting at
\(il_j\) vanishes. Finally follow the path to leaf \(i\) and add its bit.

Multiplication uses four half-size products and linear extra work
per call, reusing space. On the main branch, addresses and exponents
have \(O(L+\log(2L))\) bits. There are \(O(L)\) rounds, rates and levels,
at most \(L\) evaluations per mask block and at most \(s\) bits per
increment. Field dimensions are at most \(s\). Computing \(c_X\)
uses the bit length of \(2P_q-1\) without forming \(C\) in~\eqn{4}.
The integer tests restrict the factorial calculation to \(b\le g^2\).
Thus one coordinate takes time polynomial in \(L+b\).

Tree lengths occupy \(O(L\log(2s))\) bits. On the main branch
\(\log(2s)=O(1+g)\) and each level adds at least \(g\) bits.
Ordinary levels add at least \(L+b\) bits with total length polynomial
in \(L+b\). Stop at \(n\) and copy the indexed seed bit if clipping
applies. For the precision input use canonical binary digits, most
significant first, with an end marker (equivalently a presence
bit). Reading at most \(L+1\) digits determines \(\min(b,n)\).
A prefix of that length already represents at least \(2^L\).
Thus even a very long precision input need never be stored in full.
The height and the clipped precision fit in \(O(s)\) bits on all
branches. These are bounds on the coordinate algorithm with
read-only input and seed. The reference implementation takes Python
integers and can build the entire list of tree sizes before clipping.

\subsection{Scope of the finite checks}\label{sec:A.5}
The verifier \texttt{verify.py} checks the SHA-256 digest of the
adjacent decoder and loads those bytes. It tests finite instances of
the stopped Fourier expansion, untouched literals, both list charges,
the shared suffix budget, affine bridges, the signed telescope and
the factorial tail. On small block examples it verifies the
marginals in \sect{12.1} and compares both extrema with an exact
enumeration of moment supports. It computes the counter norms in \sect{9.2} on
\(6,12,18\) bits, counts weighted edges, solves small matching problems
with varying forms, evaluates four-state tables, compares joint laws
with identical final tapes, and checks both marginal bounds and sibling
answers in the lift. For the construction in \sect{12.3}, a
four-dimensional field example tests every single-bit change
and row orthogonality for every nonconstant character. It tests
the algebra only, below the dimension needed for the error bound.

Tests cover copying, the ordinary tree near clipping and every field
type in a reduced layout with artificial \(n=7,L=4,g=8\), bypassing
the public branch test. A second evaluation of field products and bit
streams shares some layout routines. At \(L=256,278,534\) the verifier
checks unscaled field lengths and totals without allocating the fields.
Feasible lengths lie below the main cutoff. The preceding proofs
establish the bounds for arbitrary lengths, the resource estimates
and the entropy inequalities. The finite checks do not run the main
branch at its cutoff.

\section*{Formalization}
The Lean 4 companion proves the eight numbered statements,
Theorems~\ref{thm:main}, \ref{thm:counter} and \ref{thm:sibling}
and Lemmas~\ref{lem:2}, \ref{lem:3}, \ref{lem:4}, \ref{lem:5}
and \ref{lem:7}. For Lemma~\ref{lem:5} it counts first collapses
and erases suffixes in place of the marker overlap argument.
The formal entropy proofs use seed multiplicities and retain
the exposure and subcoupling hypotheses. The sharper bounds in
\sect{4.1} and in the proofs of the two entropy theorems,
the block-marginal comparison in \sect{12.1} and the separate
generator in \sect{12.3} are proved in the paper and lie outside the numbered Lean statements.

The formal coordinate theorem identifies the bit computed from
each seed. The resource bounds in \texttt{binary\_decoder} use a
fixed register program, including the binary precision scan, loops,
array construction and field operations. They concern that cost
model. The Python implementation is tested on finite examples.

\section*{Author contributions and use of AI}
\begingroup\hyphenpenalty=10000
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.
\par\endgroup

\clearpage
\pdfbookmark[1]{References}{refs}

\end{document}